\documentclass[11pt,letterpaper]{article}

\newif\ifanonymous
\anonymousfalse
\ifdefined\ANONYMOUSMODE\anonymoustrue\fi

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[ruled,vlined,linesnumbered]{algorithm2e}
\usepackage{graphicx}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[nameinlink,capitalize]{cleveref}
\ifanonymous\else
  \usepackage{orcidlink}
\fi

\hypersetup{pdftitle={Weil Reciprocity and Elliptic-Curve Pairings in Lean 4, with a Kernel-Checked BLS12-381 Evaluation}}
\ifanonymous
  \hypersetup{pdfauthor={Anonymous Author(s)}}
\else
  \hypersetup{pdfauthor={Saurabh Kumar}}
\fi

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\theoremstyle{remark}

\newcommand{\code}[1]{{\normalfont\ttfamily\small #1}}
\newcommand{\leanref}[1]{{\normalfont\ttfamily\scriptsize #1}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\G}{\mathbb{G}}
\newcommand{\Kbar}{\overline{K}}
\newcommand{\divop}{\operatorname{div}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Nm}{\operatorname{N}}
\newcommand{\charK}{\operatorname{char}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\lcInf}{\operatorname{lc}_\infty}
\newcommand{\evalAt}{\operatorname{eval}}
\newcommand{\vertf}{\mathrm{vert}}
\newcommand{\tameProd}{\operatorname{tame}}
\newcommand{\poleDeg}{\operatorname{pdeg}}
\newcommand{\ate}{\operatorname{ate}}
\newcommand{\towerEval}{\operatorname{tower}}
\newcommand{\negY}{\operatorname{neg}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\rootMult}{\operatorname{mult}}
\newcommand{\mloop}{\operatorname{loop}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fp}{\mathfrak{p}}

\title{Weil Reciprocity and Elliptic-Curve Pairings in Lean~4,\\with a Kernel-Checked BLS12-381 Evaluation}

\ifanonymous
  \author{Anonymous Author(s)}
\else
  \author{%
    Saurabh Kumar\,\orcidlink{0009-0004-7944-3492}\\
    \small Bitcoin Data Labs\\
    \small \texttt{sorukumar@bitcoindatalabs.org}
  }
\fi
\date{23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We formalize the Weil, reduced Tate and single-loop ate pairings in Lean~4 for smooth Weierstrass curves in general five-coefficient form, over fields of any characteristic. We prove Weil reciprocity for functions with disjoint divisors, the point at infinity included; bilinearity and alternation of the Weil pairing; and its non-degeneracy when the characteristic does not divide $n$. Reciprocity follows from the product formula for tame symbols. Non-degeneracy uses $|E[n]| = n^2$, which we derive from a parallelogram law for pole degrees instead of division polynomials. We then show that the double-and-add Miller loop computes the Miller function, and that a power of the ate pairing equals a power of the Tate pairing. For BLS12-381, Lean's kernel checks the primality of $p$ and $r$, the Miller loop and the final exponentiation on the standard generators, without \code{native\_decide}. The value agrees with \code{py\_ecc}, and its inverse with the CFRG test vector. We measure what each part costs to check. We had stored the intermediate values of each exponentiation in a balanced binary tree, expecting sequential evaluation in the kernel to fail. At these sizes the shape of the tree makes no measurable difference and direct evaluation is faster, whereas storing modular inverses does pay off in the Miller loop.
\end{abstract}


\section{Introduction}
\label{sec:intro}

Pairings on elliptic curves are used in BLS signatures \cite{BonehLynnShacham04}, KZG polynomial commitments \cite{KateZaveruchaGoldberg10} and Groth16 proofs \cite{Groth16}. A common choice of curve is BLS12-381 \cite{BarretoLynnScott2003,IETFPairingFriendlyCurves}, which Ethereum, for example, offers through execution-layer precompiles (EIP-2537). A pairing is defined by evaluating a rational function at a divisor. It is computed by a loop over the bits of an integer, due to Miller \cite{Miller1986,Miller2004}, followed by a large exponentiation in $\F_{p^{12}}$. Between the definition and the loop lie divisors, Weil reciprocity and the structure of the torsion subgroups. This paper describes a Lean~4 formalization of that material on top of Mathlib \cite{deMouraUllrich21,mathlib20}, together with a check, inside Lean's kernel, of one BLS12-381 pairing value.

The results are ten theorems, numbered 1 to 10 in the text.
\begin{itemize}[leftmargin=*,itemsep=2pt]
  \item \emph{Divisors} (\Cref{thm:dedekind,thm:line-divisors}). The affine coordinate ring of a smooth Weierstrass curve is a Dedekind domain. Over an algebraically closed field principal divisors have degree zero, and a function without zeros or poles is constant. We compute the divisors of lines and verticals.
  \item \emph{Reciprocity} (\Cref{thm:weil-reciprocity}). If $\divop f$ and $\divop g$ have disjoint supports, then $f(\divop g) = g(\divop f)$. We prove the product formula $\prod_P [f,g]_P = 1$ for tame symbols, over all points including infinity. The Steinberg relation reduces it to $g = X - x_0$, where one pairs $P$ with $-P$.
  \item \emph{The Weil pairing} (\Cref{thm:miller-fun,thm:weil-basic,thm:weil-nondeg}). It is well defined, bilinear and alternating, and it is non-degenerate when $\charK K \nmid n$.
  \item \emph{Miller's loop, the Tate pairing and the ate pairing} (\Cref{thm:miller-exec,thm:tate,thm:optimal-ate}). The recursive double-and-add program returns the value of the Miller function. The reduced Tate pairing is bilinear. A fixed power of the single-loop ate pairing with any nonzero parameter $u \in \Z$ is a fixed power of the Tate pairing.
  \item \emph{BLS12-381} (\Cref{thm:bls12381}). The kernel checks that $p$ and $r$ are prime, that the tower $\F_{p^{12}}$ exists, and that the Miller loop and the final exponentiation return the listed values on the standard generators. \Cref{cor:bls-bilinear} records that the pairing is then bilinear for all scalars.
\end{itemize}

Three points needed work beyond the textbooks. First, Mathlib has no divisor theory for the projective closure of a Weierstrass curve in a form we could use, nor the statement that multiplication by $n$ is a separable isogeny. We work with the affine coordinate ring and treat infinity through the degree of the norm to $K[X]$. Second, implementations and definitions differ by an inversion: \code{py\_ecc} loops over $|u|$ and returns a value $e$, while the definition at the negative parameter $u$, and the CFRG test vector, give $e^{-1}$. We prove both. Third, the numbers have to be checked by a kernel that was not designed for arithmetic at this size. Our first guess about what would be expensive was wrong, and \Cref{sec:engineering} reports the measurements that showed it.

The Lean library EthLib \cite{EthLib} proved bilinearity of the BLS12-381 pairing before this work was started. \Cref{sec:related} says how the two developments differ. \Cref{sec:prelim} gives the definitions, \Cref{sec:m1,sec:m2,sec:m3,sec:m4,sec:m5} the proofs, \Cref{sec:verification} the organization of the Lean code and what has to be trusted, \Cref{sec:engineering} measurements and lessons, and \Cref{sec:scope} what is not proved.

\section{Related work}
\label{sec:related}

\paragraph{Pairings.}
Divisors, reciprocity and the Weil pairing are treated in \cite{Silverman2009,Washington2008}, and pairings for cryptography in \cite{Costello12}. Tame symbols and their product formula go back further; see Serre \cite[Ch.~III]{Serre1988}, and Howe \cite{Howe1996} for the connection with the Weil pairing. Frey and R{\"u}ck \cite{FreyRueck1994} brought the Tate pairing into cryptography. The ate pairing \cite{HessSmartVercauteren2006} and optimal pairings \cite{Vercauteren2010} use Frobenius to shorten the Miller loop from $\log_2 r$ to roughly $(\log_2 r)/\varphi(k)$ steps, where $k$ is the embedding degree. The BLS family of curves is from \cite{BarretoLynnScott2003}. Parameters, generators and a test vector for BLS12-381 are in the CFRG draft \cite{IETFPairingFriendlyCurves}, and the final exponentiation we check is the one of Hayashida, Hayasaka and Teruya \cite{HayashidaHayasakaTeruya2020}.

\paragraph{EthLib.}
EthLib \cite{EthLib} is a Lean~4 library of verified Ethereum primitives. It proves that the BLS12-381 and \code{alt\_bn128} pairings used by Ethereum are bilinear for all scalars and non-degenerate. Its Miller functions live on an arbitrary Weierstrass curve over an arbitrary field, and it proves reciprocity for quotients of products of lines, with $0$ allowed in both supports, and linearity of an ate-type pairing in that generality. Non-degeneracy is shown by letting the kernel evaluate the pairing of the generators. Both pairings are also shown to be powers of the reduced Tate pairing with exponents prime to $r$. It further contains primality proofs for $p$ and $r$ from Pratt certificates and the orders of the two groups of rational points. EthLib starts from an executable specification and proves what is needed about it.

We start from the general theory. What we add is the Dedekind property of the coordinate ring, divisors and reciprocity for arbitrary functions, the Weil pairing with non-degeneracy, $|E[n]| = n^2$, and the relation between the ate and Tate pairings for any curve over $\F_p$ and any parameter $u$ satisfying the hypotheses of \Cref{thm:optimal-ate}. For BLS12-381 itself EthLib proves more than our \Cref{thm:bls12381}: its bilinearity statement quantifies over all scalars, while the formal statement of \Cref{thm:bls12381} contains two instances. \Cref{cor:bls-bilinear} closes that gap on paper. We also do not determine the orders of the groups of rational points, only that $r$ annihilates the generators.

\paragraph{Elliptic curves in proof assistants.}
Bartzia and Strub \cite{BartziaStrub14,Bartzia17} formalized elliptic curves in short Weierstrass form ($\charK K \neq 2, 3$) in Coq, with divisors and the isomorphism to the Picard group. Angdinata and Xu \cite{AngdinataXu23} proved the group law for five-coefficient Weierstrass curves in any characteristic by working with ideals of the coordinate ring. That proof is in Mathlib, and our development builds on it directly. Mathlib also contains Stoll's formulas for $x(P+Q)$ and $x(P-Q)$ and the approximate parallelogram law for heights \cite{StollAddSubMap}, which we discuss in \Cref{sec:m3}. Hales and Raya \cite{HalesRaya2020} verified the group law for Edwards curves in Isabelle. Th{\'e}ry and Hanrot \cite{TheryHanrot07} used elliptic curves in Coq to check primality certificates of the kind introduced by Atkin and Morain \cite{AtkinMorain93}. (Coq has since been renamed Rocq. We use the name current when each work appeared.)

\paragraph{Verified cryptographic code.}
Fiat-Crypto \cite{ErbsenPGSC19}, HACL* \cite{ZinzindohoueBPB17}, Jasmin \cite{AlmeidaBBB+17} and CryptOpt \cite{KuepperEG+23} produce verified implementations of field arithmetic and other primitives, and Hvass, Aranha and Spitters \cite{HvassAranhaSpitters23} add field inversion. For pairing curves, the BLST-Verification project \cite{GaloisBLST20} proves parts of the \code{blst} library against Cryptol specifications: functional correctness of key generation, of deriving a public key, and of decoding points with their subgroup checks, but only memory safety for the pairing functions; its authors describe the proofs as unfinished. AUCurves \cite{AUCOBRAAUCurves} contains verified implementations in Rocq of the Miller loop, the final exponentiation and the field towers for several curves, BLS12-381 among them. It takes bilinearity and non-degeneracy as hypotheses. In ACL2, Coglio, McCarthy and Smith \cite{CoglioMcCarthySmith23} verify zero-knowledge circuits. Proofs of pairing-based schemes, such as the CertiCrypt proof of Boneh--Franklin encryption \cite{BartheOZ2011}, assume a bilinear group. \Cref{tab:related} compares the scope of the works closest to ours.

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \renewcommand{\arraystretch}{1.12}
  \begin{tabular}{@{}L{2.9cm}L{1.8cm}L{2.9cm}L{3.95cm}L{3.65cm}@{}}
    \toprule
    Work & System & Curves & Divisors and pairings & Concrete results \\
    \midrule
    Bartzia--Strub \cite{BartziaStrub14,Bartzia17} & Coq & short Weierstrass, $\charK \neq 2,3$ & divisors, Picard group & --- \\
    Angdinata--Xu \cite{AngdinataXu23} & Lean & five-coefficient, any characteristic & ideal classes, group law & --- \\
    Stoll \cite{StollAddSubMap} & Lean 4 & five-coefficient & approximate parallelogram law for heights & --- \\
    Hales--Raya \cite{HalesRaya2020} & Isabelle & Edwards, $\charK \neq 2$ & group law only & --- \\
    Th{\'e}ry--Hanrot \cite{TheryHanrot07} & Coq & short Weierstrass & group law only & primality certificates \\
    BLST-Verification \cite{GaloisBLST20} & SAW/Cryptol & BLS12-381 & memory safety of the pairing code & key generation, public keys, point decoding \\
    AUCurves \cite{AUCOBRAAUCurves} & Rocq & seven pairing curves & pairing laws assumed & Miller loop and final exponentiation code \\
    EthLib \cite{EthLib} & Lean 4 & five-coefficient, any field & reciprocity for quotients of products of lines; ate-type pairing linear & BLS12-381 and \code{alt\_bn128}: bilinear for all scalars, non-degenerate; $p$, $r$ prime \\
    This work & Lean 4 & five-coefficient, any characteristic & reciprocity for all functions; Weil, Tate and ate pairings; Weil pairing non-degenerate & BLS12-381: one value and two instances of bilinearity; $p$, $r$ prime \\
    \bottomrule
  \end{tabular}
  \caption{Scope of related developments. For EthLib we read commit \code{8fff080}.}
  \label{tab:related}
\end{table}

\section{Definitions}
\label{sec:prelim}

Let $K$ be a field and $W$ a smooth affine Weierstrass curve over $K$,
\begin{equation}
  \label{eq:weierstrass}
  W : \quad Y^2 + (a_1 X + a_3) Y = X^3 + a_2 X^2 + a_4 X + a_6, \qquad \Delta \neq 0.
\end{equation}
Nothing is assumed about $\charK K$ unless we say so. Put $b_2 = a_1^2 + 4a_2$, $b_4 = 2a_4 + a_1 a_3$, $b_6 = a_3^2 + 4a_6$ and $b_8 = a_1^2 a_6 + 4 a_2 a_6 - a_1 a_3 a_4 + a_2 a_3^2 - a_4^2$, so that $\Delta = -b_2^2 b_8 - 8 b_4^3 - 27 b_6^2 + 9 b_2 b_4 b_6$. Write
\[
  C(X) := X^3 + a_2 X^2 + a_4 X + a_6, \qquad L(X) := a_1 X + a_3 .
\]
The \emph{coordinate ring} $R := K[X,Y]/(Y^2 + LY - C)$ is free over $K[X]$ with basis $\{1, Y\}$; its fraction field is the \emph{function field} $K(W)$. The group $W(K)$ consists of the point at infinity, written $0$, and the solutions $(x,y) \in K^2$ of \eqref{eq:weierstrass}, all of which are nonsingular because $\Delta \neq 0$. We have $-(x,y) = (x, \negY(x,y))$ with $\negY(x,y) := -y - a_1 x - a_3$. For $n \ge 1$ let $E[n] := \{P \in W(K) : nP = 0\}$. We write $\Nm(h) \in K[X]$ for the norm of $h \in R$ over $K[X]$.

\begin{definition}[Orders, divisors, values]
  \label{def:val-eval}
  For an affine point $P = (x,y)$ let $\fm_P := \langle X - x, Y - y\rangle \subset R$ and let $h \mapsto h(P)$ be the evaluation $R \to R/\fm_P \cong K$.
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
    \item For nonzero $h \in R$ set $\ord_0(h) := -\deg \Nm(h)$ and $\ord_P(h) := \mult(\fm_P, \langle h\rangle)$ for affine $P$. For $f = a/b \in K(W)^\times$ set $\ord_P(f) := \ord_P(a) - \ord_P(b)$. By convention $\ord_P(0) := 0$.
    \item If $f \neq 0$ has only finitely many points with $\ord_P(f) \neq 0$ (by \Cref{thm:dedekind} this always holds), then $\divop f := \sum_{P \in W(K)} \ord_P(f)[P]$. The degree of $\sum_P n_P[P]$ is $\sum_P n_P$.
    \item For nonzero $h = p(X) + q(X)Y$ let
      \[
        \lcInf(h) := \begin{cases}
          \lc(p) & \text{if } q = 0 \text{ or } 2\deg q + 3 < 2\deg p,\\
          \lc(q) & \text{otherwise.}
        \end{cases}
      \]
    \item The value $\evalAt_P(f) \in K$ is defined as follows. If $P$ is affine and $f = a/b$ with $a, b \in R$ and $b(P) \neq 0$, it is $a(P)/b(P)$. If $P = 0$, $f = a/b \neq 0$ and $\ord_0(f) = 0$, it is $\lcInf(a)/\lcInf(b)$. In all other cases it is $0$.
    \item For a divisor $D = \sum_P n_P[P]$ whose support is disjoint from that of $\divop f$, let $f(D) := \prod_P \evalAt_P(f)^{n_P}$.
  \end{enumerate}
\end{definition}

Over a field that is not algebraically closed, $\divop f$ records only the zeros and poles at $K$-rational points.

\begin{definition}[Miller functions and pairings]
  \label{def:pairings}
  Let $\vertf_0 := 1$ and $\vertf_{(x,y)} := X - x$. Let $\ell_{0,Q} = \ell_{P,0} := 1$. For affine $P = (x_1,y_1)$ and $Q = (x_2,y_2)$ let $\ell_{P,Q} := X - x_1$ if $Q = -P$, and $\ell_{P,Q} := Y - (\lambda(X - x_1) + y_1)$ otherwise, where $\lambda$ is the slope of the chord or tangent through $P$ and $Q$. Let $g_{0,Q} = g_{P,0} := 1$ and $g_{P,Q} := \ell_{P,Q}/\vertf_{P+Q}$ for affine $P$, $Q$.

  The \emph{Miller functions} are $f_{0,P} := 1$ and $f_{n+1,P} := f_{n,P}\, g_{nP,P}$ for $n \in \N$, and $f_{-m,P} := (f_{m,P}\,\vertf_{mP})^{-1}$ for $m > 0$.
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
    \item \emph{Weil pairing.} For $P, Q \in E[n]$ and a point $S$ with $S, Q+S \notin \{0,P\}$,
      \[
        e_n(P,Q) := \frac{f_{n,P}\bigl([Q+S]-[S]\bigr)}{\bigl(f_{n,Q}\, g_{Q,S}^{-n}\bigr)\bigl([P]-[0]\bigr)} .
      \]
    \item \emph{Reduced Tate pairing.} Let $|K| = q$ and $n \mid q-1$. For $P \in E[n]$, $Q \in W(K)$ and $S$ with $S, Q+S \notin \{0,P\}$,
      \[
        \langle P,Q\rangle_n := f_{n,P}\bigl([Q+S]-[S]\bigr)^{(q-1)/n}.
      \]
    \item \emph{Ate pairing.} Let $|K| = q$, $r \mid q-1$ and $u \in \Z$. Put $\ate_u(Q,P) := 1$ if $Q = 0$ or $P = 0$, and otherwise
      \[
        \ate_u(Q,P) := \evalAt_P(f_{u,Q})^{(q-1)/r}.
      \]
  \end{enumerate}
\end{definition}

The ate pairing in (3) uses one Miller function. For BLS curves, with $u$ the curve parameter, it is the optimal ate pairing. For other families the optimal pairing is a product of several Miller functions and Frobenius twists \cite{Vercauteren2010}, which we do not treat. In the Lean files the function is nevertheless called \code{optimalAtePairing}.

\paragraph{Total definitions.}
In Lean these are total functions, and a reader of the statements should know the default values. $\ord_P(0)$ is $0$. The value $\evalAt_P(f)$ is $0$ at a pole. The fraction $a/b$ in \Cref{def:val-eval} is picked by \code{Classical.choose}, and so is the shift $S$ in $e_n$ and $\langle\cdot,\cdot\rangle_n$, which are $1$ if no shift exists or if an argument is not $n$-torsion where it should be. Theorems~\ref{thm:dedekind}, \ref{thm:weil-basic}(1) and \ref{thm:tate}(1) show that the choices do not matter. Nothing in the statements depends on a default value being meaningful.

\paragraph{The loop.}
Over a field with decidable equality let $\vertf^{\mathrm{ex}}_S(Q) := x_Q - x_S$, let $\ell^{\mathrm{ex}}_{S,T}(Q)$ be $x_Q - x_S$ if $T = -S$ and $y_Q - (\lambda(x_Q - x_S) + y_S)$ otherwise, and let $g^{\mathrm{ex}}_{S,T}(Q) := \ell^{\mathrm{ex}}_{S,T}(Q)/\vertf^{\mathrm{ex}}_{S+T}(Q)$; the first two are $1$ when one of the points involved is $0$, and $g^{\mathrm{ex}}_{S,T}$ is $1$ when $S = 0$ or $T = 0$. \Cref{alg:miller} is Miller's loop. It recurses on $\lfloor n/2\rfloor$, which processes the bits of $n$ from the top. We write $\mloop_n(P,Q)$ for its first component.

\begin{algorithm}[t]
  \DontPrintSemicolon
  \caption{Miller's loop (\code{millerLoopAux}, \code{millerLoopExec}).}
  \label{alg:miller}
  \KwIn{$n \in \N$ and points $P, Q \in W(K)$.}
  \KwOut{A pair $(f, T) \in K \times W(K)$; $\mloop_n(P,Q) := f$.}
  \SetKwFunction{FMiller}{Miller}
  \SetKwProg{Fn}{function}{:}{}
  \Fn{\FMiller{$P, Q, n$}}{
    \lIf{$n = 0$}{\Return $(1, 0)$}
    \lIf{$n = 1$}{\Return $(1, P)$}
    $(f, T) \leftarrow \FMiller{$P, Q, \lfloor n / 2 \rfloor$}$\;
    $f_2 \leftarrow f^2 \cdot g^{\mathrm{ex}}_{T, T}(Q)$;\quad $T_2 \leftarrow T + T$\;
    \lIf{$n$ is even}{\Return $(f_2, T_2)$}
    \lElse{\Return $\bigl(f_2 \cdot g^{\mathrm{ex}}_{T_2, P}(Q),\; T_2 + P\bigr)$}
  }
\end{algorithm}

\section{The coordinate ring and divisors of lines}
\label{sec:m1}

\begin{lemma}[Conjugates and norms]
  \label{lem:conj-norm}
  For $h = p + qY \in R$ with $p, q \in K[X]$ let $h' := (p - qL) - qY$. Then
  \begin{equation}
    \label{eq:conj-norm}
    h h' = \Nm(h) = p^2 - pqL - q^2 C ,
  \end{equation}
  and if $h \neq 0$,
  \begin{equation}
    \label{eq:weighted-deg}
    \deg \Nm(h) = \max(2\deg p,\; 2\deg q + 3) \neq 1 .
  \end{equation}
  In particular $\Nm(h) = 0$ only for $h = 0$.
\end{lemma}

This is due to Angdinata and Xu \cite[Lem.~14]{AngdinataXu23}; Mathlib has it as \code{norm\_smul\_basis} and \code{degree\_norm\_smul\_basis}. We include the short proof because \eqref{eq:weighted-deg} is used throughout.

\begin{proof}
  In $K[X,Y]$ we have $(p + qY)\bigl((p - qL) - qY\bigr) - (p^2 - pqL - q^2C) = -q^2(Y^2 + LY - C)$, which is $0$ in $R$. Multiplication by $h$ has matrix $\begin{psmallmatrix} p & qC \\ q & p - qL\end{psmallmatrix}$ in the basis $\{1,Y\}$, with determinant $p^2 - pqL - q^2C$. This gives \eqref{eq:conj-norm}. For the degree, recall that $C$ is monic of degree $3$ and $\deg L \le 1$. If $p, q \neq 0$, then $2\deg p$ is even, $\deg(q^2C) = 2\deg q + 3$ is odd, and $\deg(pqL) \le \deg p + \deg q + 1$ is smaller than the larger of the two. So the leading terms of $p^2$ and $q^2C$ cannot cancel. The cases $p = 0$ and $q = 0$ are clear, and $1$ is neither of the form $2a$ nor $2b + 3$.
\end{proof}

\begin{lemma}[Local rings]
  \label{lem:local-dvr}
  For every affine $P = (x,y) \in W(K)$ the localization $R_{\fm_P}$ is a discrete valuation ring.
\end{lemma}

\begin{proof}
  $R$ is a Noetherian domain, integral over $K[X]$, so $R_{\fm_P}$ is a Noetherian local domain; it is not a field because $0 \neq X - x \in \fm_P$. We show that its maximal ideal is principal. Subtracting the equation of $W$ at $(x,y)$ from the equation at $(X,Y)$ gives, in $R$,
  \begin{equation}
    \label{eq:dvr-identity}
    (Y - y)\bigl(Y - \negY(x,y)\bigr) = (X - x)\,\theta, \qquad
    \theta := X^2 + (x + a_2)X + (x^2 + a_2x + a_4) - a_1Y .
  \end{equation}
  At $P$ the two cofactors take the values
  \[
    \theta(P) = 3x^2 + 2a_2x + a_4 - a_1y, \qquad
    \bigl(Y - \negY(x,y)\bigr)(P) = 2y + a_1x + a_3 ,
  \]
  which up to sign are the partial derivatives of the Weierstrass equation. Since $P$ is nonsingular, one of them is nonzero. If $\theta(P) \neq 0$, then $\theta$ is a unit in $R_{\fm_P}$ and $\fm_P R_{\fm_P} = \langle Y - y\rangle$. If $2y + a_1x + a_3 \neq 0$, then $\fm_P R_{\fm_P} = \langle X - x\rangle$.
\end{proof}

\begin{lemma}[Maximal ideals]
  \label{lem:nullstellensatz}
  Let $K$ be algebraically closed.
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=1pt]
    \item $P \mapsto \fm_P$ is a bijection from $W(K) \setminus \{0\}$ to the nonzero prime ideals of $R$.
    \item $\dim_K(R/\fp^e) = e$ for every nonzero prime $\fp$ and every $e \in \N$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (1) If $X - x_1$ and $Y - y_1$ vanish at $(x_2,y_2)$, the points are equal, so the map is injective. Let $\fp \neq 0$ be prime. As $R$ is integral over $K[X]$, the prime ideal $\fp \cap K[X]$ is nonzero, hence generated by some $X - x$. Choose a root $y$ of $T^2 + L(x)T - C(x)$ and put $P = (x,y)$. By \cite[Lem.~10]{AngdinataXu23}, $\langle X - x\rangle = \fm_P\,\fm_{-P}$. So $\fp$ contains $\fm_P$ or $\fm_{-P}$, and equals it by maximality.

  (2) By (1) and \Cref{lem:local-dvr}, $R$ is a Dedekind domain with $R/\fp \cong K$. We use induction on $e$; the case $e = 0$ is trivial. Choose $a \in \fp^e \setminus \fp^{e+1}$. The $K$-linear map $R \to \fp^e/\fp^{e+1}$, $h \mapsto ha$, has kernel $\fp$. It is surjective, because $\langle a\rangle + \fp^{e+1}$ has $\fp$-adic valuation $e$ and valuation $0$ at every other prime, hence equals $\fp^e$. So $\dim_K(\fp^e/\fp^{e+1}) = 1$ and $\dim_K(R/\fp^{e+1}) = \dim_K(R/\fp^e) + 1$.
\end{proof}

\begin{theorem}[Dedekind property and degrees]
  \label{thm:dedekind}
  Let $W$ be a smooth affine Weierstrass curve over a field $K$.
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
    \item $R$ is a Dedekind domain.
    \item For nonzero $f, g \in K(W)$ and $P \in W(K)$, $P = 0$ included, $\ord_P$ is well defined, $\ord_P(fg) = \ord_P(f) + \ord_P(g)$, and $\ord_P(f+g) \ge \min(\ord_P(f), \ord_P(g))$ if $f + g \neq 0$. The set $\{P \in W(K) : \ord_P(f) \neq 0\}$ is finite, and $(\divop f)(P) = \ord_P(f)$.
    \item For nonzero $h \in R$, $\ord_0(h) = -\deg\Nm(h)$ and $\ord_P(h) = \mult(\fm_P, \langle h\rangle)$ for affine $P$.
    \item If $K$ is algebraically closed and $f \neq 0$, then $\deg(\divop f) = 0$, and $\divop f = 0$ implies $f \in K^\times$.
  \end{enumerate}
\end{theorem}

\begin{proof}
  (1) $R$ is a Noetherian domain of dimension at most one, so only integral closedness is left. Over $\Kbar$ every localization at a nonzero prime is a discrete valuation ring by \Cref{lem:local-dvr,lem:nullstellensatz}, so $\overline{R} := R \otimes_K \Kbar$ is integrally closed. Let $\alpha = a/s \in K(W)$ be integral over $R$, with $a, s \in R$. Then $\alpha \in \overline{R}$. With $d := \Nm(s) = ss'$ we have $\alpha d = as' = p_0 + q_0Y$ with $p_0, q_0 \in K[X]$, and comparing coefficients of $1$ and $Y$ in $\overline{R}$ shows that $d$ divides $p_0$ and $q_0$ in $\Kbar[X]$. Division with remainder does not change under field extension, so $d$ divides $p_0$ and $q_0$ in $K[X]$, and $\alpha = p_0/d + (q_0/d)Y \in R$.

  (2), (3) At infinity, multiplicativity of the norm and \eqref{eq:weighted-deg} give the two rules on $R$. At an affine point $\ord_P$ is the $\fm_P$-adic valuation of a Dedekind domain. If $a/b = a_1/b_1$, then $ab_1 = a_1b$, so $\ord_P(a) - \ord_P(b) = \ord_P(a_1) - \ord_P(b_1)$, and the rules extend to $K(W)$. A nonzero ideal of $R$ has finitely many prime factors, and $P \mapsto \fm_P$ is injective, so supports are finite.

  (4) It suffices to treat $h \in R \setminus \{0\}$. Since $R$ is free of finite rank over $K[X]$, $\dim_K(R/\langle h\rangle) = \deg\Nm(h)$ \cite[Lem.~16]{AngdinataXu23}. By the Chinese remainder theorem and \Cref{lem:nullstellensatz}(2) this dimension is $\sum_\fp \mult(\fp, \langle h\rangle)$, which by \Cref{lem:nullstellensatz}(1) is $\sum_{P \neq 0} \ord_P(h)$. So $\deg(\divop h) = 0$. If $\divop f = 0$, then $f$ has valuation $0$ at every prime of $R$, so $f = h \in R$, and $\deg\Nm(h) = -\ord_0(h) = 0$. By \eqref{eq:weighted-deg}, $h = p$ with $\deg p = 0$.
\end{proof}

\begin{theorem}[Divisors of lines]
  \label{thm:line-divisors}
  Let $W$ be smooth over a field $K$ with decidable equality and let $P, Q \in W(K)$. Then $\vertf_P$, $\ell_{P,Q}$ and $g_{P,Q}$ are nonzero, and
  \begin{align*}
    \divop(\vertf_P) &= [P] + [-P] - 2[0], \\
    \divop(\ell_{P,Q}) &= [P] + [Q] + [-(P+Q)] - 3[0] \qquad (P, Q \neq 0), \\
    \divop(g_{P,Q}) &= [P] + [Q] - [P+Q] - [0].
  \end{align*}
\end{theorem}

\begin{proof}
  For $P = (x,y)$ we have $\deg\Nm(X - x) = 2$, so $\ord_0(\vertf_P) = -2$, and $\langle X - x\rangle = \fm_P\fm_{-P}$ gives the affine part, with multiplicity $2$ when $P = -P$.

  Let $P = (x_1,y_1)$ and $Q = (x_2,y_2)$. If $Q = -P$, then $\ell_{P,Q} = \vertf_P$ and the formula is the previous one. Otherwise $P + Q = (x_3,y_3)$ is affine and $\ell_{P,Q} = Y - \Lambda(X)$ with $\deg\Lambda \le 1$, so $\ord_0(\ell_{P,Q}) = -3$ by \eqref{eq:weighted-deg}. By \cite[Lem.~12]{AngdinataXu23} (\code{XYIdeal\_mul\_XYIdeal}),
  \[
    \langle X - x_3\rangle\,\fm_P\,\fm_Q = \langle \ell_{P,Q}\rangle\,\fm_{P+Q} .
  \]
  Replacing $\langle X - x_3\rangle$ by $\fm_{P+Q}\fm_{-(P+Q)}$ and comparing multiplicities gives the affine part. This covers chords, tangents and inflection points alike. The last formula is the difference of the first two when $P, Q \neq 0$; if $P = 0$ or $Q = 0$, both sides are $0$.
\end{proof}

\section{Weil reciprocity}
\label{sec:m2}

We first show that $\evalAt_P$ is a ring homomorphism on the valuation ring at $P$, for $P = 0$ as well, and then prove the product formula for tame symbols.

\begin{lemma}[Values]
  \label{lem:eval-ring}
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=1pt]
    \item For nonzero $h_1, h_2, h \in R$,
      \begin{equation}
        \label{eq:lc-norm-sign}
        \lcInf(h_1h_2) = \lcInf(h_1)\lcInf(h_2), \qquad
        \lc(\Nm(h)) = (-1)^{\deg\Nm(h)}\lcInf(h)^2 .
      \end{equation}
      Hence $\lcInf(a/b) := \lcInf(a)/\lcInf(b)$ is a well-defined homomorphism $K(W)^\times \to K^\times$, and it is the identity on $K^\times$.
    \item For $P \in W(K)$ let $\cO_P := \{f : f = 0 \text{ or } \ord_P(f) \ge 0\}$. Then $\evalAt_P : \cO_P \to K$ is a homomorphism of $K$-algebras, and for $0 \neq f \in \cO_P$ we have $\evalAt_P(f) = 0$ if and only if $\ord_P(f) > 0$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (1) Let $h_i = p_i + q_iY$. Then
  \[
    h_1h_2 = (p_1p_2 + q_1q_2C) + (p_1q_2 + q_1p_2 - q_1q_2L)Y .
  \]
  Call $h_i$ \emph{even} if $q_i = 0$ or $2\deg q_i + 3 < 2\deg p_i$, and \emph{odd} otherwise; this is the parity of $\deg\Nm(h_i)$. If both are even, $p_1p_2$ dominates. If $h_1$ is even and $h_2$ is odd, $p_1q_2Y$ dominates, and symmetrically. If both are odd, $q_1q_2C$ dominates, and $C$ is monic. In each case the leading coefficient is the product. The second formula is read off from $\Nm(h) = p^2 - pqL - q^2C$: the leading coefficient is $\lc(p)^2$ in the even case and $-\lc(q)^2$ in the odd case.

  (2) Let $P$ be affine. As $R_{\fm_P}$ is the valuation ring of $\ord_P$, each $f \in \cO_P$ is $a/b$ with $b(P) \neq 0$, and the claims follow from those for $h \mapsto h(P)$. Let $P = 0$. Multiplicativity is (1). For additivity write $f_i = h_i/b$ with a common denominator. If $\deg\Nm(h_1) > \deg\Nm(h_2)$, then $\lcInf(h_1 + h_2) = \lcInf(h_1)$. If the degrees agree, $h_1$ and $h_2$ have the same parity, and either $\lcInf(h_1) + \lcInf(h_2) \neq 0$ is the leading coefficient of the sum, or the leading terms cancel and $\ord_0(f_1 + f_2) > \ord_0(f_1)$.
\end{proof}

\begin{definition}[Tame symbol]
  \label{def:tame}
  For $f, g \in K(W)^\times$ and $P \in W(K)$, with $a := \ord_P(f)$ and $b := \ord_P(g)$, let
  \[
    [f,g]_P := (-1)^{ab}\,\evalAt_P\!\left(\frac{f^{\,b}}{g^{\,a}}\right) \in K^\times , \qquad
    \tameProd(f,g) := \prod_P [f,g]_P .
  \]
\end{definition}

The argument of $\evalAt_P$ has order $0$ at $P$, so $[f,g]_P$ is indeed nonzero. It is $1$ unless $P$ lies in the support of $\divop f$ or $\divop g$, so the product is finite.

\begin{lemma}[Tame symbols]
  \label{lem:tame-alg}
  Let $f, f_1, f_2, g \in K(W)^\times$ and $P \in W(K)$.
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=1pt]
    \item $[g,f]_P = [f,g]_P^{-1}$, $[f_1f_2,g]_P = [f_1,g]_P[f_2,g]_P$ and $[f,-f]_P = 1$.
    \item If $f \neq 1$, then $[f,1-f]_P = 1$ (Steinberg relation).
    \item If $K$ is algebraically closed, then $\tameProd(c,g) = 1$ for $c \in K^\times$, $\tameProd(f,f) = 1$, and if $f \neq g$,
      \begin{equation}
        \label{eq:steinberg-red}
        \tameProd(f,g) = \tameProd(f,f-g)\,\tameProd(f-g,g) .
      \end{equation}
    \item If $\divop f$ and $\divop g$ have disjoint supports, then $\tameProd(f,g) = f(\divop g)/g(\divop f)$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (1) The first two are immediate from the definition. For the third, let $n = \ord_P(f)$; then $[f,-f]_P = (-1)^{n^2}(-1)^{-n} = 1$.

  (2) Let $n = \ord_P(f)$. If $n < 0$, then $\ord_P(1-f) = n$ and $f/(1-f) = (f^{-1} - 1)^{-1}$ has value $-1$, so $[f,1-f]_P = (-1)^{n^2}(-1)^n = 1$. If $n > 0$, then $1 - f$ has value $1$ and the symbol is $1$. If $n = 0$ and $\ord_P(1-f) > 0$, then $f$ has value $1$ and the symbol is $1$. If both orders are $0$, the symbol is $1$ by definition.

  (3) For constants, $\tameProd(c,g) = c^{\deg(\divop g)} = 1$ by \Cref{thm:dedekind}(4). In particular $\tameProd(f,f) = \tameProd(f,-f)\tameProd(f,-1) = 1$. Let $h := f - g$. Then $1 - f/h = -g/h$, and (2) and bimultiplicativity give
  \[
    1 = \tameProd\!\left(\frac{f}{h}, -\frac{g}{h}\right) = \frac{\tameProd(f,g)\,\tameProd(h,h)}{\tameProd(f,h)\,\tameProd(h,g)} = \frac{\tameProd(f,g)}{\tameProd(f,h)\,\tameProd(h,g)} .
  \]

  (4) Here $[f,g]_P$ is $\evalAt_P(f)^{\ord_P(g)}$ on the support of $\divop g$ and $\evalAt_P(g)^{-\ord_P(f)}$ on the support of $\divop f$.
\end{proof}

\begin{lemma}[The case $g = X - x_0$]
  \label{lem:norm-reciprocity}
  Let $K$ be algebraically closed.
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=1pt]
    \item $\sigma(Y) := -Y - a_1X - a_3$ defines an involution $\sigma$ of the $K[X]$-algebra $R$, with $h\,\sigma(h) = \Nm(h)$, $h + \sigma(h) \in K[X]$ and $\ord_{-P}(h) = \ord_P(\sigma(h))$ for affine $P$.
    \item For affine $P = (x,y)$ and $h \in R \setminus \{0\}$,
      \begin{equation}
        \label{eq:fiber-mult}
        \rootMult_x(\Nm(h)) =
        \begin{cases}
          \ord_P(h) + \ord_{-P}(h) & \text{if } P \neq -P,\\
          \ord_P(h) & \text{if } P = -P,
        \end{cases}
      \end{equation}
      where $\rootMult_x$ is the multiplicity of $x$ as a root.
    \item $\tameProd(h, X - x_0) = 1$ for $h \in R \setminus \{0\}$ and $x_0 \in K$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (1) The polynomial $Y^2 + LY - C$ is invariant under $Y \mapsto -Y - L$, so $\sigma$ is well defined. It sends $p + qY$ to the conjugate $(p - qL) - qY$ of \Cref{lem:conj-norm}, and $h + \sigma(h) = 2p - qL$. Since $\sigma(h)(P) = h(-P)$, it exchanges $\fm_P$ and $\fm_{-P}$.

  (2) By \Cref{thm:line-divisors}, a polynomial $g \in K[X]$ has $\ord_P(g) = e_P\rootMult_x(g)$ with $e_P = 2$ if $P = -P$ and $e_P = 1$ otherwise. Apply this to $\Nm(h) = h\,\sigma(h)$, whose order at $P$ is $\ord_P(h) + \ord_{-P}(h)$ by (1).

  (3) We use induction on $n := \deg\Nm(h)$. If $h = (X - x_0)h_1$ with $h_1 \in R$, then $\deg\Nm(h_1) = n - 2$, and the claim follows from \Cref{lem:tame-alg}. Assume that $X - x_0$ does not divide $h$. Let $P_0$ be a point above $x_0$ and write $\Nm(h) = (X - x_0)^k N_1$ with $N_1(x_0) \neq 0$, so that $n = k + \deg N_1$. There are three contributions.

  \emph{At infinity.} Here $\ord_0(h) = -n$ and $\ord_0(X - x_0) = -2$. By \eqref{eq:lc-norm-sign},
  \[
    [h, X - x_0]_0 = \lcInf(h)^{-2} = (-1)^n\lc(N_1)^{-1} .
  \]

  \emph{Above $x_0$.} We claim that the contribution is $(-1)^kN_1(x_0)$.

  Suppose first that $P_0 \neq -P_0$. Since $\langle X - x_0\rangle = \fm_{P_0}\fm_{-P_0}$ does not divide $h$, one of the two orders of $h$ is $0$, say $\ord_{-P_0}(h) = 0$. Then $\ord_{P_0}(h) = k$ by \eqref{eq:fiber-mult}, and the contribution is
  \[
    (-1)^k\evalAt_{P_0}\!\left(\frac{h}{(X - x_0)^k}\right)\evalAt_{-P_0}(h)
    = (-1)^k\evalAt_{P_0}\!\left(\frac{h\,\sigma(h)}{(X - x_0)^k}\right) = (-1)^kN_1(x_0) .
  \]

  Suppose now that $P_0 = -P_0$. Then $\langle X - x_0\rangle = \fm_{P_0}^2$, so $\ord_{P_0}(X - x_0) = 2$ and $k = \ord_{P_0}(h) \le 1$. If $k = 0$, the symbol is $h(P_0)^2 = h(P_0)\,\sigma(h)(P_0) = N_1(x_0)$. Let $k = 1$. We show that $\sigma(h)/h$ has value $-1$ at $P_0$. Let $s := h + \sigma(h) \in K[X]$. If $s = 0$, then $\sigma(h)/h = -1$ identically. Otherwise $\ord_{P_0}(s)$ is even, being $2\rootMult_{x_0}(s)$, and at least $1$, because $h$ and $\sigma(h)$ both have order $1$. Hence it is at least $2$, and $\sigma(h)/h + 1 = s/h$ vanishes at $P_0$. Evaluating
  \[
    \frac{h^2}{X - x_0}\cdot\frac{\sigma(h)}{h} = \frac{\Nm(h)}{X - x_0} = N_1
  \]
  at $P_0$ gives $\evalAt_{P_0}(h^2/(X - x_0)) = -N_1(x_0)$, which is the symbol, since its sign is $(-1)^{1\cdot 2} = 1$.

  \emph{Elsewhere.} At a point above $x \neq x_0$ the function $X - x_0$ has order $0$ and value $x - x_0$. By \eqref{eq:fiber-mult} the points above $x$ contribute $(x - x_0)^{-\rootMult_x(N_1)}$. Since $N_1(x_0) = \lc(N_1)\prod_x(x_0 - x)^{\rootMult_x(N_1)}$, together they contribute $(-1)^{\deg N_1}\lc(N_1)/N_1(x_0)$.

  The product of the three contributions is $(-1)^{n + k + \deg N_1} = 1$.
\end{proof}

\begin{theorem}[Weil reciprocity]
  \label{thm:weil-reciprocity}
  Let $K$ be algebraically closed and let $f, g \in K(W)^\times$ be such that $\divop f$ and $\divop g$ have disjoint supports. Then
  \[
    f(\divop g) = g(\divop f) .
  \]
\end{theorem}

\begin{proof}
  We show that $\tameProd(f,g) = 1$ for all $f, g \in K(W)^\times$; the theorem then follows from \Cref{lem:tame-alg}(4). Every nonzero $g \in K[X]$ is a constant times a product of factors $X - x_i$. So by \Cref{lem:tame-alg,lem:norm-reciprocity} we have $\tameProd(f,g) = 1$ whenever $f$ or $g$ lies in $K(X)^\times$. By bimultiplicativity it remains to treat $h_i = p_i + q_iY \in R$ with $q_1, q_2 \neq 0$. Put $f_i := h_i/q_i = Y + p_i/q_i$. Then $\tameProd(h_1,h_2) = \tameProd(f_1,f_2)$, because $q_i \in K(X)^\times$. The difference $f_1 - f_2$ lies in $K(X)$. If it is $0$, use $\tameProd(f_1,f_1) = 1$. Otherwise \eqref{eq:steinberg-red} gives
  \[
    \tameProd(f_1,f_2) = \tameProd(f_1, f_1 - f_2)\,\tameProd(f_1 - f_2, f_2) = 1 . \qedhere
  \]
\end{proof}

The formal statement of \Cref{thm:weil-reciprocity} is the version for disjoint supports. The product formula for all $f$ and $g$ is the lemma \code{tameProd\_eq\_one} in the Lean files, and we use it in the proofs of \Cref{thm:weil-basic,thm:tate}.

\section{Miller functions and the Weil pairing}
\label{sec:m3}

\begin{theorem}[Miller functions]
  \label{thm:miller-fun}
  Let $W$ be smooth over a field $K$ with decidable equality and let $P \in W(K)$.
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
    \item For $n \ge 1$, $f_{n,P} \neq 0$ and $\divop(f_{n,P}) = n[P] - [nP] - (n-1)[0]$. If $nP = 0$ this is $n[P] - n[0]$.
    \item $f_{a+b,P} = f_{a,P}\,f_{b,P}\,g_{aP,bP}$ for $a, b \ge 1$.
  \end{enumerate}
\end{theorem}

\begin{proof}
  (1) Use induction on $n$ and \Cref{thm:line-divisors}: $n[P] - [nP] - (n-1)[0]$ plus $[nP] + [P] - [(n+1)P] - [0]$ is $(n+1)[P] - [(n+1)P] - n[0]$.

  (2) The functions $\vertf_S$, $\ell_{S,T}$ and $g_{S,T}$ have $\lcInf = 1$, hence so has $f_{n,P}$. By (1) and \Cref{thm:line-divisors} both sides have the same divisor over $\Kbar$, so by \Cref{thm:dedekind}(4) they differ by a constant $c$. Applying $\lcInf$ gives $c = 1$. Since $K(W) \to \Kbar(W)$ is injective, equality holds over $K$.
\end{proof}

\begin{theorem}[The Weil pairing]
  \label{thm:weil-basic}
  Let $K$ be algebraically closed with decidable equality, $W$ smooth, and $n \ge 1$ with $n \neq 0$ in $K$. For $P, P_1, P_2, Q, Q_1, Q_2 \in E[n]$:
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
    \item The value $e_n(P,Q)$ of \Cref{def:pairings}(1) is the same for every $S$ with $S, Q+S \notin \{0,P\}$.
    \item $e_n(P_1+P_2,Q) = e_n(P_1,Q)\,e_n(P_2,Q)$ and $e_n(P,Q_1+Q_2) = e_n(P,Q_1)\,e_n(P,Q_2)$.
    \item $e_n(P,P) = 1$, $e_n(Q,P) = e_n(P,Q)^{-1}$, $e_n(P,Q) \neq 0$ and $e_n(P,Q)^n = 1$.
  \end{enumerate}
\end{theorem}

The hypothesis $n \neq 0$ in $K$ is part of the formal statement, but the proof does not use it.

\begin{proof}
  $W(K)$ is infinite, because $K$ is and every $x \in K$ is the first coordinate of a point. So points outside any finite set exist. For $A \in E[n]$ and $S \in W(K)$ put
  \[
    H(A,S) := f_{n,A}\,g_{A,S}^{-n}, \qquad D(A,S) := [A+S] - [S] ,
  \]
  so that $\divop H(A,S) = n\,D(A,S)$, $H(A,0) = f_{n,A}$ and $e_n(P,Q) = f_{n,P}(D(Q,S))/H(Q,S)(D(P,0))$. For $S$ as in (1) the supports $\{P,0\}$ and $\{Q+S,S\}$ are disjoint, so $e_n(P,Q) \neq 0$.

  \emph{Independence of the shift.} Let $\{P+T,T\}$ be disjoint from $\{Q+S_i,S_i\}$ for $i = 1, 2$, and let $\varphi := g_{Q,S_2}/g_{Q,S_1}$. Then $\divop\varphi = D(Q,S_1) - D(Q,S_2)$ and $H(Q,S_1)/H(Q,S_2) = \varphi^n$. By \Cref{thm:weil-reciprocity},
  \[
    \frac{H(P,T)(D(Q,S_1))}{H(P,T)(D(Q,S_2))} = H(P,T)(\divop\varphi) = \varphi(D(P,T))^n = \frac{H(Q,S_1)(D(P,T))}{H(Q,S_2)(D(P,T))} .
  \]
  So $H(P,T)(D(Q,S))/H(Q,S)(D(P,T))$ does not depend on $S$, and by symmetry not on $T$. The case $T = 0$ is (1). Passing through a shift $S_0$ that is admissible for both $0$ and $T$ gives
  \begin{equation}
    \label{eq:weil-sym}
    e_n(P,Q) = \frac{H(P,T)(D(Q,S))}{H(Q,S)(D(P,T))} \qquad\text{if } \{P+T,T\} \cap \{Q+S,S\} = \emptyset .
  \end{equation}
  Exchanging $(P,T)$ and $(Q,S)$ gives $e_n(Q,P) = e_n(P,Q)^{-1}$.

  \emph{Bilinearity.} Choose $S$ outside $\{0, P_1, P_2, P_1+P_2, -Q, P_1-Q, P_2-Q, P_1+P_2-Q\}$. The functions $f_{n,P_1+P_2}/(f_{n,P_1}f_{n,P_2})$ and $g_{P_1,P_2}^{-n}$ have the same divisor, so they differ by a constant, which cancels on the degree-zero divisor $D := D(Q,S)$. With \Cref{thm:weil-reciprocity},
  \begin{align*}
    \frac{f_{n,P_1+P_2}(D)}{f_{n,P_1}(D)\,f_{n,P_2}(D)}
      &= g_{P_1,P_2}^{-1}(nD) = g_{P_1,P_2}^{-1}\bigl(\divop H(Q,S)\bigr) = H(Q,S)\bigl(\divop g_{P_1,P_2}^{-1}\bigr) \\
      &= \frac{H(Q,S)([P_1+P_2]-[0])}{H(Q,S)([P_1]-[0])\;H(Q,S)([P_2]-[0])} .
  \end{align*}
  This is additivity in the first argument, and skew-symmetry gives the second. Since $e_n(0,Q) = 1$, induction gives $e_n(P,Q)^n = e_n(nP,Q) = 1$.

  \emph{Alternation.} Let $P \neq 0$, choose $S \notin \{0,P,-P\}$, and put $f := f_{n,P}$, $g := g_{P,S}$ and $h := fg^{-n} = H(P,S)$. The supports of $\divop f = n[P] - n[0]$ and $\divop g = [P] + [S] - [P+S] - [0]$ are not disjoint. The tame symbols are
  \begin{align*}
    [f,g]_P &= (-1)^n\evalAt_P(h), & [f,g]_0 &= (-1)^n\evalAt_0(h)^{-1}, \\
    [f,g]_S &= \evalAt_S(f), & [f,g]_{P+S} &= \evalAt_{P+S}(f)^{-1},
  \end{align*}
  and $1$ elsewhere. As $\tameProd(f,g) = 1$, we get
  \[
    e_n(P,P) = \frac{\evalAt_{P+S}(f)/\evalAt_S(f)}{\evalAt_P(h)/\evalAt_0(h)} = 1 . \qedhere
  \]
\end{proof}

From here to the end of the section, $K$ is algebraically closed, $W$ is smooth, and $x, y \in K(W)$ are the classes of $X$ and $Y$. The proof of non-degeneracy uses three lemmas. We work with the points of $W$ over the function field $K(W)$, in particular with the \emph{generic point} $G := (x,y) \in W(K(W))$, and with $W(K) \subset W(K(W))$.

\begin{lemma}[Translations and multiplication by $n$]
  \label{lem:trans-formal}
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=1pt]
    \item For $Q \in W(K)$ there is a unique $K$-automorphism $\tau_Q^*$ of $K(W)$ that sends the coordinates of $G$ to those of $G + Q$. The map $Q \mapsto \tau_Q^*$ is an injective homomorphism, and for all $S \in W(K)$,
      \[
        \ord_S(\tau_Q^*f) = \ord_{S+Q}(f), \qquad \evalAt_S(\tau_Q^*f) = \evalAt_{S+Q}(f) \quad (f \in \cO_{S+Q}).
      \]
    \item Let $E_1$ be the set of $A \in W(K(W))$ with $A = 0$ or $\ord_0(x(A)) < 0$, and let $t(A) := -x(A)/y(A)$, $t(0) := 0$. Then $E_1$ is closed under addition, $\ord_0(t(A)) \ge 1$ if $t(A) \neq 0$, and $t(A+B) \equiv t(A) + t(B) \pmod{\fm_0^2}$, where $\fm_0^2 = \{f : f = 0 \text{ or } \ord_0(f) \ge 2\}$.
    \item Let $n \ge 1$ with $n \neq 0$ in $K$. Then $nG = (x_n,y_n)$ is affine with $\ord_0(x_n) = -2$ and $\ord_0(y_n) = -3$, and $(x,y) \mapsto (x_n,y_n)$ defines a $K$-embedding $[n]^* : K(W) \to K(W)$ with $\tau_S^* \circ [n]^* = [n]^* \circ \tau_{nS}^*$ and $\ord_S([n]^*f) = \ord_{nS}(f)$ for all $S \in W(K)$. Multiplication by $n$ is surjective on $W(K)$, and $E[n]$ is finite.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (1) If $A = (x_A,y_A) \in W(K(W))$ has $x_A \notin K$, then $x_A$ is transcendental over $K$, and $(x,y) \mapsto (x_A,y_A)$ defines an embedding $K(W) \to K(W)$. This applies to $A = G + Q$. Indeed, if $x(G+Q)$ were in $K$, then $y(G+Q)$, being a root of a quadratic over $K$, would be in $K$ too, so $G + Q \in W(K)$ and $G \in W(K)$, which is false. The composition rule follows, and $\tau_{-Q}^*$ is the inverse of $\tau_Q^*$.

  For the orders let $t := -x/y$ and $s := -1/y$, so $\ord_0(t) = 1$, $\ord_0(s) = 3$, and $s = t^3 + a_1ts + a_2t^2s + a_3s^2 + a_4ts^2 + a_6s^3$. Let $Q = (x_Q,y_Q)$, $z := t - x_Qs$ and $\mu := (y - y_Q)/(x - x_Q) = -(1 + y_Qs)/z$. Elimination gives
  \[
    \tau_Q^*(x) - x_Q = \frac{c_Ys^2 + c_Xs^2t + c_9s^3}{sz^2}, \qquad
    \tau_Q^*(y) - y_Q = -(\mu + a_1)\bigl(\tau_Q^*(x) - x_Q\bigr) - c_Y ,
  \]
  with $c_Y = 2y_Q + a_1x_Q + a_3$, $c_X = 3x_Q^2 + 2a_2x_Q + a_4 - a_1y_Q$ and $c_9 = y_Q^2 + a_1x_Qy_Q - 2x_Q^3 - a_2x_Q^2 + a_6$. Note $\ord_0(sz^2) = 5$. If $c_Y \neq 0$, then $X - x_Q$ is a uniformizer at $Q$ and its image has order $1$ at $0$. If $c_Y = 0$, then $c_X \neq 0$, the image of $X - x_Q$ has order $2$, and that of the uniformizer $Y - y_Q$ has order $1$. So $\tau_Q^*$ maps a uniformizer at $Q$ to one at $0$. Writing $f$ as a unit at $Q$ times a power of it gives the claim for $S = 0$, and composing with $\tau_S^*$ gives the general case.

  (2) For $A = (x_1,y_1) \in E_1$ the Weierstrass equation gives $2\ord_0(y_1) = 3\ord_0(x_1)$. So $t_1 := t(A)$ has positive order, $s_1 := -1/y_1$ has order $3\ord_0(t_1)$, and $t(A) + t(-A) = x_1(a_1x_1 + a_3)/(y_1\negY(x_1,y_1))$ lies in $\fm_0^2$. Let $A, B \in E_1$ with $A, B, A + B \neq 0$, with coordinates $(t_1,s_1)$ and $(t_2,s_2)$. In the $(t,s)$-plane the line through $A$ and $B$ is $s = \lambda t + \nu$ with $\lambda = N/D$, where
  \begin{align*}
    N &= t_1^2 + t_1t_2 + t_2^2 + a_1s_1 + a_2s_1(t_1 + t_2) + a_4s_1^2, \\
    D &= 1 - a_1t_2 - a_2t_2^2 - a_3(s_1 + s_2) - a_4t_2(s_1 + s_2) - a_6(s_1^2 + s_1s_2 + s_2^2) .
  \end{align*}
  So $\ord_0(\lambda) \ge 2$ and $\ord_0(\nu) = \ord_0(s_1 - \lambda t_1) \ge 3$. Let $t_3$ be the coordinate of the third intersection point $-(A+B)$. Vieta's formula gives $(1 + a_2\lambda + a_4\lambda^2 + a_6\lambda^3)(t_1 + t_2 + t_3) = -(a_1\lambda + a_2\nu + a_3\lambda^2 + 2a_4\lambda\nu + 3a_6\lambda^2\nu)$, so $t_1 + t_2 + t_3 \in \fm_0^2$. Combine this with $t(A+B) + t_3 \in \fm_0^2$.

  (3) By (2), $t(nG) \equiv n\,t(G) \pmod{\fm_0^2}$. As $n \neq 0$ in $K$ and $\ord_0(t(G)) = 1$, we get $\ord_0(t(nG)) = 1$, which gives the orders of $x_n$ and $y_n$, and $[n]^*$ exists because $x_n \notin K$. The commutation rule holds because $n(G + S) = nG + nS$. For $h = p(X) + q(X)Y \in R$ the orders $\ord_0(p(x_n)) = -2\deg p$ and $\ord_0(q(x_n)y_n) = -(2\deg q + 3)$ differ, so $\ord_0([n]^*h) = \ord_0(h)$. Composing with $\tau_S^*$ gives $\ord_S([n]^*f) = \ord_{nS}(f)$. Let $Q = (x_0,y_0)$ and $f := [n]^*(X - x_0)$. Then $\ord_0(f) = -2$ and $\deg(\divop f) = 0$, so some $S$ has $0 < \ord_S(f) = \ord_{nS}(X - x_0)$. Hence $nS = \pm Q$, and multiplication by $n$ is surjective. Every $S \in E[n]$ is a pole of $x_n$, so $E[n]$ is finite.
\end{proof}

Next we count $E[n]$. For $f \in K(W)^\times$ let $\poleDeg(f) := \sum_P \max(0, -\ord_P(f))$ be the number of poles with multiplicity, let $\poleDeg(0) := 0$, and for an affine point $A \in W(K(W))$ let $\poleDeg(A) := \poleDeg(x(A))$. We show that $\poleDeg$ satisfies a parallelogram law and conclude $\poleDeg(nG) = 2n^2$. The idea goes back to Manin's proof of the Hasse bound, which determines a degree function from such a law; see Chahal, Soomro and Top \cite{ChahalSoomroTop2014}. The formulas for $x(A+B) + x(A-B)$ and $x(A+B)\,x(A-B)$, and the polynomial identity \eqref{eq:bezout-delta}, are classical \cite[VIII.4]{Silverman2009}. Stoll \cite{StollAddSubMap} has formalized them in Mathlib, where \code{addSubMap} is the map $(x_1x_2 : x_1 + x_2 : 1) \mapsto (W_2 : W_1 : \delta^2)$ in the notation below, and has used them for the \emph{approximate} parallelogram law of the naive height. For the pole degree the law is an equality, because the local error terms are the orders of the function $\delta^2$, and these add up to $0$. This argument needs neither the general division polynomials nor degrees of isogenies, and it does not distinguish characteristics. We do not know a reference for it in this form.

\begin{lemma}[Parallelogram law]
  \label{lem:parallelogram}
  Let $\Psi(t) := 4t^3 + b_2t^2 + 2b_4t + b_6$ and $\Phi(t) := t^4 - b_4t^2 - 2b_6t - b_8$.
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=1pt]
    \item In $\Z[a_1,a_2,a_3,a_4,a_6,t]$,
      \begin{equation}
        \label{eq:bezout-delta}
        \bigl(12t^3 - b_2t^2 - 10b_4t + b_2b_4 - 27b_6\bigr)\Psi(t) + \bigl(-48t^2 - 8b_2t + b_2^2 - 32b_4\bigr)\Phi(t) = \Delta .
      \end{equation}
    \item If $A, B \in W(K(W))$ are affine and $x(A) \neq x(B)$, then
      \begin{equation}
        \label{eq:parallelogram}
        \poleDeg(A+B) + \poleDeg(A-B) = 2\poleDeg(A) + 2\poleDeg(B) .
      \end{equation}
    \item $mG$ is affine and $\poleDeg(mG) = 2m^2$ for all $m \ge 1$. If $n \neq 0$ in $K$, then $|E[n]| = n^2$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (1) Expand.

  (2) In this proof $\ord_P(0) := +\infty$, since some of the functions below may be zero. Let $x_1 := x(A)$, $x_2 := x(B)$, $x_\pm := x(A \pm B)$ and $\delta := x_1 - x_2 \neq 0$. The addition formulas give
  \begin{align*}
    \delta^2(x_+ + x_-) &= W_1 := 2(x_1 + x_2)x_1x_2 + b_2x_1x_2 + b_4(x_1 + x_2) + b_6, \\
    \delta^2\,x_+x_- &= W_2 := x_1^2x_2^2 - b_4x_1x_2 - b_6(x_1 + x_2) - b_8 .
  \end{align*}
  For $x_1 = x_2 = t$ the right-hand sides become $\Psi(t)$ and $\Phi(t)$. Fix $P \in W(K)$ and let $h_i := \max(0, -\ord_P(x_i))$. Gauss's lemma for $(T - x_+)(T - x_-)$ gives
  \begin{align*}
    \max(0,-\ord_P(x_+)) + \max(0,-\ord_P(x_-))
      &= \max\bigl(0, -\ord_P(x_+ + x_-), -\ord_P(x_+x_-)\bigr) \\
      &= \ord_P(\delta^2) - \min\bigl(\ord_P(\delta^2), \ord_P(W_1), \ord_P(W_2)\bigr) .
  \end{align*}
  We claim that the minimum is $-(2h_1 + 2h_2)$. It is at least that, by inspection of the terms.
  \begin{itemize}[leftmargin=*,itemsep=1pt]
    \item If $x_1$ and $x_2$ both have a pole at $P$, then $x_1^2x_2^2$ has strictly smaller order than every other term of $W_2$, and $\ord_P(W_2) = -(2h_1 + 2h_2)$.
    \item If only one of them has a pole, then $\ord_P(\delta^2) = -(2h_1 + 2h_2)$.
    \item If neither has a pole, we have to show that $\delta^2$, $W_1$ and $W_2$ do not all vanish at $P$. If they did, then $x_1$ and $x_2$ would have the same value $t_0$ at $P$, and $\Psi(t_0) = \Phi(t_0) = 0$, contradicting \eqref{eq:bezout-delta}.
  \end{itemize}
  Therefore $\max(0,-\ord_P(x_+)) + \max(0,-\ord_P(x_-)) = 2h_1 + 2h_2 + \ord_P(\delta^2)$. Summing over $P$ and using $\deg(\divop\delta^2) = 0$ gives \eqref{eq:parallelogram}.

  (3) The only pole of $x$ is at $0$, of order $2$, so $\poleDeg(G) = 2$. Next, $2G \neq 0$: otherwise $Y = -Y - a_1X - a_3$ in $R$, so $2 = a_1 = a_3 = 0$ in $K$ and $\Delta = 0$. In $R$ we have $\Psi(x) = (2y + a_1x + a_3)^2$, because the difference is a multiple of the Weierstrass equation, and hence $x(2G) = \Phi(x)/\Psi(x)$. At an affine point $\Phi(x)$ and $\Psi(x)$ do not both vanish, by \eqref{eq:bezout-delta}, so $x(2G)$ has a pole of order $\ord_P(\Psi(x))$ there. At $0$ it has a pole of order $8 + \ord_0(\Psi(x))$, because $\ord_0(\Phi(x)) = -8$ and $\ord_0(\Psi(x)) \ge -6$. The sum is $8 + \deg(\divop\Psi(x)) = 8$.

  Let $m \ge 3$ and assume the claim for smaller indices. Since $\poleDeg((m-1)G) = 2(m-1)^2 > 2 = \poleDeg(G)$, we have $x((m-1)G) \neq x(G)$; in particular $mG \neq 0$. With $A = (m-1)G$ and $B = G$, \eqref{eq:parallelogram} gives $\poleDeg(mG) = 4(m-1)^2 + 4 - 2(m-2)^2 = 2m^2$.

  Finally, let $n \neq 0$ in $K$. By \Cref{lem:trans-formal}(3), $\ord_P(x_n) = \ord_{nP}(x)$ is $-2$ if $P \in E[n]$ and at least $0$ otherwise. So $2n^2 = \poleDeg(x_n) = 2|E[n]|$.
\end{proof}

\begin{lemma}[{Functions invariant under $E[n]$}]
  \label{lem:descent}
  Let $n \ge 1$ with $n \neq 0$ in $K$.
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=1pt]
    \item A function $f \in K(W)$ lies in $[n]^*K(W)$ if and only if $\tau_Q^*f = f$ for all $Q \in E[n]$.
    \item A divisor $D = \sum_P n_P[P]$ on $W(K)$ with $\deg D = 0$ and $\sum_P n_PP = 0$ in $W(K)$ is principal.
    \item If $\divop h = [P] - [0]$ for some $h \in K(W)^\times$, then $P = 0$.
  \end{enumerate}
\end{lemma}

Part (2) is the easier direction of the Abel--Jacobi theorem. In (1) we need only the simplest estimate in the direction of Riemann--Roch, $\dim\cL(D) \le \deg D + 1$.

\begin{proof}
  (1) For an effective divisor $D$ let $\cL(D) := \{g : g = 0 \text{ or } \divop g + D \ge 0\}$. Then $\dim_K\cL(D) \le \deg D + 1$. For $D = 0$ this is \Cref{thm:dedekind}(4). If $D = D' + [P]$ and $t_P$ is a uniformizer at $P$, then $\cL(D')$ is the kernel of the linear form $g \mapsto \evalAt_P(g\,t_P^{D(P)})$ on $\cL(D)$.

  Let $f$ be nonconstant with $d := \poleDeg(f)$, and let $F_0$ be a field with $K(f) \subseteq F_0 \subseteq K(W)$. We claim $[K(W) : F_0] \le d$. Suppose $w_1, \dots, w_{d+1}$ were linearly independent over $F_0$. Let $D_w$ be the sum of the pole divisors of the $w_i$, let $e := \deg D_w + 1$, and let $D$ be $D_w$ plus $e$ times the pole divisor of $f$. The $(d+1)(e+1)$ products $f^jw_i$ with $0 \le j \le e$ lie in $\cL(D)$, whose dimension is at most $\deg D + 1 = e(d+1)$. So there is a relation $\sum_i p_i(f)w_i = 0$ with polynomials $p_i$, not all zero. As $f$ is transcendental, not all $p_i(f) \in F_0$ are zero, a contradiction.

  Consider
  \[
    F_0 := K(x_n) \;\subseteq\; F_1 := [n]^*K(W) \;\subseteq\; F_2 := K(W)^{E[n]} \;\subseteq\; K(W),
  \]
  where $F_1 \subseteq F_2$ because $\tau_Q^*[n]^* = [n]^*\tau_{nQ}^* = [n]^*$ for $Q \in E[n]$. We have $[K(W):F_0] \le \poleDeg(x_n) = 2n^2$. Nonzero elements of $F_0$ have even order at $0$, while $\ord_0(y_n) = -3$, so $y_n \notin F_0$ and $[F_1:F_0] \ge 2$. By Artin's theorem and \Cref{lem:parallelogram}(3), $[K(W):F_2] = |E[n]| = n^2$. Hence
  \[
    2n^2 \ge [F_1:F_0]\,[F_2:F_1]\,[K(W):F_2] \ge 2\,[F_2:F_1]\,n^2 ,
  \]
  and $F_1 = F_2$.

  (2) Modulo principal divisors, \Cref{thm:line-divisors} gives $-[P] \equiv [-P] - 2[0]$ and $[A] + [B] \equiv [A+B] + [0]$. The first rule removes negative coefficients away from $0$. Then, by induction on $\sum_{P \neq 0}|n_P|$, the second gives $D \equiv \bigl[\sum_P n_PP\bigr] + (\deg D - 1)[0]$. Under the hypotheses the right-hand side is $0$.

  (3) If $P \neq 0$, then $h$ has no affine pole, so $h \in R$, and $\deg\Nm(h) = -\ord_0(h) = 1$, contradicting \eqref{eq:weighted-deg}.
\end{proof}

\begin{theorem}[Non-degeneracy]
  \label{thm:weil-nondeg}
  Let $K$ be algebraically closed with decidable equality, $W$ smooth, and $n \ge 1$ with $n \neq 0$ in $K$. If $P \in E[n]$ and $e_n(P,Q) = 1$ for all $Q \in E[n]$, then $P = 0$.
\end{theorem}

\begin{proof}
  Choose $P'$ with $nP' = P$ and let $D := \sum_{T \in E[n]}([P'+T] - [T])$. Then $\deg D = 0$, and the points of $D$ add up to $n^2P' = nP = 0$. By \Cref{lem:descent}(2), $D = \divop\gamma$ for some $\gamma \in K(W)^\times$. The coefficient of $D$ at $S$ is $1$ if $nS = P$, minus $1$ if $nS = 0$ (and $0$ if both or neither hold), so $\divop(\gamma^n) = nD = \divop([n]^*f_{n,P})$.

  Let $Q \in E[n]$. Then $\tau_Q^*\gamma$ has the same divisor as $\gamma$, so $\tau_Q^*\gamma = \zeta_Q\gamma$ with $\zeta_Q \in K^\times$. We show $\zeta_Q = e_n(P,Q)$. Let $nT_Q = Q$, let $B := E[n] \cup (P' + E[n])$, which contains the support of $\divop\gamma$, choose $S' \notin B \cup (B - T_Q) \cup (B - Q)$, and let $S := nS'$. Then $S, Q+S \notin \{0,P\}$. The function
  \[
    h_Q := f_{n,T_Q}\,g_{T_Q,S'}^{-n}\,g_{Q,S'}
    \quad\text{has divisor}\quad
    n\bigl([T_Q+S'] - [S']\bigr) - \bigl([Q+S'] - [S']\bigr),
  \]
  whose support is disjoint from $B$. By \Cref{thm:weil-reciprocity}, $\gamma(\divop h_Q) = h_Q(\divop\gamma)$. We compute both sides.

  On the left, $\gamma^n$ and $[n]^*f_{n,P}$ differ by a constant, which cancels on $[T_Q+S'] - [S']$, and $\gamma([Q+S'] - [S']) = (\tau_Q^*\gamma)(S')/\gamma(S') = \zeta_Q$. So
  \[
    \gamma(\divop h_Q) = \zeta_Q^{-1}\,\bigl([n]^*f_{n,P}\bigr)\bigl([T_Q+S'] - [S']\bigr) = \zeta_Q^{-1}\,f_{n,P}\bigl([Q+S] - [S]\bigr) .
  \]
  On the right, let $N_Q := \prod_{T \in E[n]}\tau_T^*h_Q$. Its divisor is that of $[n]^*H(Q,S)$, with $H$ as in the proof of \Cref{thm:weil-basic}, so
  \[
    h_Q(\divop\gamma) = N_Q\bigl([P'] - [0]\bigr) = \bigl([n]^*H(Q,S)\bigr)\bigl([P'] - [0]\bigr) = H(Q,S)\bigl([P] - [0]\bigr) .
  \]
  Comparing the two gives $\zeta_Q = e_n(P,Q)$.

  Now suppose $e_n(P,Q) = 1$ for all $Q \in E[n]$. Then $\gamma$ is invariant under $E[n]$, and $\gamma = [n]^*h$ by \Cref{lem:descent}(1). For $A \in W(K)$ choose $S$ with $nS = A$; then $\ord_A(h) = \ord_S(\gamma)$, so $\divop h = [P] - [0]$. By \Cref{lem:descent}(3), $P = 0$.
\end{proof}

\section{The Miller loop, the Tate pairing and the ate pairing}
\label{sec:m4}

\begin{lemma}[Change of fields]
  \label{lem:field-map}
  Let $\iota : K \to K'$ be a homomorphism of fields, and write $\iota_*$ for the induced maps on points, divisors and functions. For $f \in K(W)$, $P \in W(K)$ and a divisor $D$ with support disjoint from that of $\divop f$,
  \[
    \ord_{\iota_*P}(\iota_*f) = \ord_P(f), \qquad
    \evalAt_{\iota_*P}(\iota_*f) = \iota(\evalAt_P(f)), \qquad
    (\iota_*f)(\iota_*D) = \iota(f(D)) .
  \]
\end{lemma}

\begin{proof}
  At $0$, $\iota$ preserves degrees and leading coefficients. At an affine $P$ let $z \in \{X - x, Y - y\}$ be the uniformizer from \Cref{lem:local-dvr}. The same partial derivative is nonzero at $\iota_*P$, so $\iota_*z$ is a uniformizer there. For $h \in R \setminus \{0\}$ there are $a, b \in R \setminus \fm_P$ with $hb = z^ka$, $k = \ord_P(h)$. Applying $\iota_*$ keeps $a$ and $b$ nonzero at the point and gives the first two claims. The third follows.
\end{proof}

\begin{theorem}[The loop computes the Miller function]
  \label{thm:miller-exec}
  Let $W$ be smooth over a field $K$ with decidable equality, $n \ge 1$ and $P, Q \in W(K)$ with $Q \neq 0$ and $Q \neq \pm kP$ for $1 \le k \le n$. Then \Cref{alg:miller} returns the pair $\bigl(\evalAt_Q(f_{n,P}),\, nP\bigr)$. In particular $\mloop_n(P,Q) = \evalAt_Q(f_{n,P})$.
\end{theorem}

\begin{proof}
  By definition $\vertf^{\mathrm{ex}}_S(Q) = \evalAt_Q(\vertf_S)$ and $\ell^{\mathrm{ex}}_{S,T}(Q) = \evalAt_Q(\ell_{S,T})$. If $Q \neq \pm(S+T)$, then $\vertf_{S+T}$ has order $0$ at $Q$, and $g^{\mathrm{ex}}_{S,T}(Q) = \evalAt_Q(g_{S,T})$ by \Cref{lem:eval-ring}(2).

  We use strong induction on $n$; the case $n = 1$ is clear. Let $n \ge 2$ and $m := \lfloor n/2\rfloor$. By induction the recursive call returns $(\evalAt_Q(f_{m,P}), mP)$. By \Cref{thm:miller-fun}(1), $f_{m,P}$ has order $0$ at $Q$, and $Q \neq \pm 2mP$ since $2m \le n$. So \Cref{thm:miller-fun}(2) with $a = b = m$ gives $f_2 = \evalAt_Q(f_{m,P}^2\,g_{mP,mP}) = \evalAt_Q(f_{2m,P})$ and $T_2 = 2mP$. If $n = 2m + 1$, the same argument with $a = 2m$ and $b = 1$ gives the result.
\end{proof}

\begin{theorem}[The reduced Tate pairing]
  \label{thm:tate}
  Let $K$ be a finite field with $q$ elements, $W$ smooth with $|W(K)| > 8$, and $n \ge 1$ a divisor of $q - 1$. For $P, P_1, P_2 \in E[n]$ and $Q, Q_1, Q_2, T \in W(K)$:
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
    \item The value $\langle P,Q\rangle_n$ of \Cref{def:pairings}(2) is the same for every $S$ with $S, Q+S \notin \{0,P\}$.
    \item $\langle P,nT\rangle_n = 1$ and $\langle P,Q\rangle_n^n = 1$.
    \item $\langle P_1+P_2,Q\rangle_n = \langle P_1,Q\rangle_n\langle P_2,Q\rangle_n$ and $\langle P,Q_1+Q_2\rangle_n = \langle P,Q_1\rangle_n\langle P,Q_2\rangle_n$.
    \item If $Q \notin \{0,P\}$, then $\langle P,Q\rangle_n = \evalAt_Q(f_{n,P})^{(q-1)/n}$.
  \end{enumerate}
\end{theorem}

\begin{proof}
  The arguments below need a shift outside a set of at most $8$ points, which exists because $|W(K)| > 8$. We apply the results of \Cref{sec:m2} over $\Kbar$ and return to $K$ by \Cref{lem:field-map}. If $a \in K^\times$, then $(a^n)^{(q-1)/n} = 1$; we say that $n$-th powers are killed by the final exponentiation.

  (1) For two shifts $S_1$, $S_2$ let $\varphi := g_{Q,S_2}/g_{Q,S_1}$. \Cref{thm:weil-reciprocity} for $f_{n,P}$ and $\varphi$ gives
  \[
    \frac{f_{n,P}([Q+S_1] - [S_1])}{f_{n,P}([Q+S_2] - [S_2])} = \left(\frac{\evalAt_P(\varphi)}{\evalAt_0(\varphi)}\right)^{n},
  \]
  whose $(q-1)/n$-th power is $1$.

  (2), (3) Clearly $\langle P,Q\rangle_n^n$ is a $(q-1)$-st power, hence $1$. For the second argument choose $S \notin \{0, P, -Q_1, P-Q_1, -(Q_1+Q_2), P-(Q_1+Q_2)\}$ and write
  \[
    [Q_1+Q_2+S] - [S] = \bigl([Q_1+S] - [S]\bigr) + \bigl([Q_2+(Q_1+S)] - [Q_1+S]\bigr) ;
  \]
  by (1) the last bracket may be used to compute $\langle P,Q_2\rangle_n$. So $\langle P,nT\rangle_n = \langle P,T\rangle_n^n = 1$. For the first argument, $f_{n,P_1+P_2}\,g_{P_1,P_2}^n$ and $f_{n,P_1}f_{n,P_2}$ have the same divisor and $\lcInf = 1$, so they are equal. Evaluate at $[Q+S] - [S]$ with $S$ outside $\{0, P_1, P_2, P_1+P_2, -Q, P_1-Q, P_2-Q, P_1+P_2-Q\}$; the $n$-th power is killed.

  (4) For $P = 0$ both sides are $1$. Let $P \neq 0$, choose an admissible $S$, and consider $\tameProd(f_{n,P},g_{Q,S}) = 1$. The symbol at $P$ is $\evalAt_P(g_{Q,S})^{-n}$. At $0$ it is $(-1)^n$, since both functions have $\lcInf = 1$. The points $Q$, $S$ and $Q+S$ together contribute $\evalAt_Q(f_{n,P})\evalAt_S(f_{n,P})/\evalAt_{Q+S}(f_{n,P})$. Hence
  \[
    f_{n,P}\bigl([Q+S] - [S]\bigr) = \evalAt_Q(f_{n,P})\,\bigl(-\evalAt_P(g_{Q,S})^{-1}\bigr)^n ,
  \]
  and the $n$-th power is killed.
\end{proof}

\begin{theorem}[The ate pairing]
  \label{thm:optimal-ate}
  Let $p$ be prime, $k \ge 1$, and $r \ge 1$ a divisor of $p^k - 1$. Let $K \supseteq \F_p$ be a field with $p^k$ elements, $W$ a smooth curve defined over $\F_p$ with $|W(K)| > 8$, and $\pi$ the $p$-power Frobenius on $W(K)$. Let $u \in \Z \setminus \{0\}$ satisfy $r \mid u^k - 1$ and $\gcd(u-1,r) = 1$. Put
  \[
    m := \frac{u^k - 1}{r}, \qquad c := \sum_{i=0}^{k-1}u^{k-1-i}p^i,
  \]
  $\G_2 := \{Q \in E[r] : \pi Q = uQ\}$ and $\G_1 := \{P \in W(K) : \pi P = P\}$. For $Q \in \G_2$ and $P \in \G_1$:
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
    \item $\ate_u(Q,P)^r = 1$ and $\ate_u(Q,P)^c = \langle Q,P\rangle_r^m$.
    \item If $\gcd(c,r) = 1$, then $\ate_u$ is bilinear on $\G_2 \times \G_1$.
    \item If $\gcd(c,r) = \gcd(m,r) = 1$, then $\ate_u(Q,P) = 1$ if and only if $\langle Q,P\rangle_r = 1$.
  \end{enumerate}
\end{theorem}

The formal statement assumes $k \ge 1$ and $u \neq 0$, but the proof uses neither. We do not assume $P \in E[r]$, so $\G_1$ is all of $W(\F_p)$.

\begin{proof}
  \Cref{thm:miller-fun} extends to negative indices: for $m > 0$ the function $f_{-m,Q} = (f_{m,Q}\vertf_{mQ})^{-1}$ has divisor $-m[Q] - [-mQ] + (m+1)[0]$ and $\lcInf = 1$. Comparing divisors over $\Kbar$ and leading coefficients gives, for all $a, b \in \Z$,
  \[
    f_{a+b,Q} = f_{a,Q}\,f_{b,Q}\,g_{aQ,bQ}, \qquad f_{ab,Q} = f_{a,Q}^{\,b}\,f_{b,aQ} .
  \]
  Iterating the second identity, and using $u^k = rm + 1$ and $rQ = 0$, we get
  \begin{equation}
    \label{eq:ate-ff-id}
    \prod_{i=0}^{k-1}f_{u,u^iQ}^{\,u^{k-1-i}} = f_{u^k,Q} = f_{rm,Q}\,f_{1,Q}\,g_{rmQ,Q} = f_{rm,Q} = f_{r,Q}^{\,m}\,f_{m,rQ} = f_{r,Q}^{\,m} .
  \end{equation}
  \Cref{lem:field-map} for the Frobenius of $K$ gives $\evalAt_{\pi P}(f_{u,\pi Q}) = \evalAt_P(f_{u,Q})^p$.

  (1) If $Q = 0$ or $P = 0$, both pairings are $1$. Otherwise $P \neq aQ$ for all $a \in \Z$: if $P = aQ$, then $(u-1)P = \pi(aQ) - aQ = \pi P - P = 0$ and $rP = 0$, so $P = 0$ because $\gcd(u-1,r) = 1$. So none of the functions in \eqref{eq:ate-ff-id} has a zero or pole at $P$. As $\pi^iQ = u^iQ$ and $\pi P = P$, we have $\evalAt_P(f_{u,u^iQ}) = \evalAt_P(f_{u,Q})^{p^i}$, and evaluating \eqref{eq:ate-ff-id} at $P$ gives
  \[
    \evalAt_P(f_{u,Q})^c = \evalAt_P(f_{r,Q})^m .
  \]
  Raise this to the power $(p^k-1)/r$ and use \Cref{thm:tate}(4). Also $\ate_u(Q,P)^r = \evalAt_P(f_{u,Q})^{p^k-1} = 1$.

  (2) Choose integers $a, b$ with $ac + br = 1$. By (1), $\ate_u(Q,P) = \langle Q,P\rangle_r^{ma}$, and (2) follows from \Cref{thm:tate}(3).

  (3) If $\gcd(m,r) = 1$ as well, then $\gcd(ma,r) = 1$, and both pairings take values in the $r$-th roots of unity.
\end{proof}

\section{BLS12-381}
\label{sec:m5}

Let $u := -|u|$ with $|u| := \mathtt{0xd201000000010000}$, and
\[
  r := |u|^4 - |u|^2 + 1, \qquad p := \tfrac13(|u|+1)^2r - |u| .
\]
These have $255$ and $381$ bits. The curve is $E : y^2 = x^3 + 4$ over $\F_p$, with a generator $G_1 \in E(\F_p)$ and a generator $G_2' = (x',y')$ of a subgroup of the twist $E' : y^2 = x^3 + 4(1+\alpha)$ over $\F_{p^2} = \F_p(\alpha)$, $\alpha^2 = -1$ \cite[\S4.2.1]{IETFPairingFriendlyCurves}. \Cref{app:bls-vectors} lists the numbers. If $K$ is an extension field of $\F_p$ with elements $\alpha$, $v$, $w$ satisfying
\begin{equation}
  \label{eq:tower}
  \alpha^2 + 1 = 0, \qquad v^3 = 1 + \alpha, \qquad w^2 = v ,
\end{equation}
then $G_2 := (x'/w^2, y'/w^3)$ is a point of $E(K)$, and for $\mathbf{c} \in \N^{12}$ we put
\[
  \towerEval(\alpha,v,w;\mathbf{c}) := \sum_{j=0}^{1}\sum_{i=0}^{2}\bigl(c_{6j+2i} + c_{6j+2i+1}\alpha\bigr)v^iw^j .
\]

\subsection{Certificates}
\label{sec:chains}

The numerical facts are checked by Boolean functions on natural numbers. Lean's kernel evaluates these functions, and a proof of the form \code{rfl} or \code{by decide +kernel} records that the result is \code{true}. Long computations are given as data of the type
\[
  \mathrm{Chain} ::= \mathrm{single}(\mathit{step}) \mid \mathrm{split}(\mathit{mid},\, \mathit{left},\, \mathit{right}),
\]
a binary tree whose leaves are the steps and whose inner nodes store the state in the middle. The checker verifies the left part from the start state to $\mathit{mid}$ and the right part from $\mathit{mid}$ to the end state. A single soundness lemma, proved by induction on the tree, covers all uses: exponentiation in $\F_p$, $\F_{p^2}$ and $\F_{p^{12}}$, scalar multiplication on $E$, and the Miller loop. \Cref{sec:ablation} examines whether this design was worth it.

Steps that involve a division store the inverse, and the checker multiplies. All arithmetic is modular arithmetic on natural numbers, where subtraction is truncated at $0$. We compute $a - b$ as $(a + p - (b \bmod p)) \bmod p$, so that no subtraction underflows. Only the checker for steps on $E(\F_p)$ avoids subtraction altogether, by moving terms to the other side of the congruence.

\subsection{Primality}

\begin{lemma}[$p$ and $r$ are prime]
  \label{lem:bls-prime}
  $p$ and $r$ are prime, and $r \mid p^{12} - 1$. For every homomorphism from $\Z/p\Z$ to a field $K$, the image of $G_1$ is a point of $E(K)$ with $rG_1 = 0$.
\end{lemma}

\begin{proof}
  \emph{$r$ is prime.} We use Pocklington's criterion \cite{Pocklington14}. We have $|u| = 2^{16}\cdot 906349\cdot 254760293$, and the primality of the last two factors follows from smaller Pocklington certificates along the chains $1607 \to 906349$ and $359 \to 110573 \to 2653753 \to 63690073 \to 254760293$. Put $F := |u|^2$. It divides $r - 1 = |u|^2(|u|^2 - 1)$, and $r = F^2 - F + 1 < F^2$. For each prime $\ell \mid F$, a certificate shows that $5^{(r-1)/\ell} - 1$ is invertible modulo $r$, and that $5^{r-1} \equiv 1$. If $r$ were composite, it would have a prime factor $\ell_0$ with $\ell_0^2 \le r$. By the criterion $F$ divides $\ell_0 - 1$, so $r < F^2 < \ell_0^2 \le r$, a contradiction.

  \emph{$rG_1 = 0$.} Let $\beta \in \Z/p\Z$ be the cube root of unity in \Cref{tab:bls-params}. The map $\varphi(x,y) := (\beta x,y)$ is an endomorphism of $E$, and $P + \varphi(P) + \varphi^2(P) = 0$ for affine $P$ with $x \neq 0$, since the three points lie on a horizontal line. Two certificates, each with $63$ doublings and $5$ additions, compute $|u|G_1$ and $|u|\cdot|u|G_1$ and show that
  \[
    |u|^2G_1 = (\beta x(G_1), -y(G_1)) = -\varphi(G_1) .
  \]
  Their steps contain inverses modulo $p$, so they remain valid after any homomorphism $\Z/p\Z \to K$. Applying the identity twice gives $|u|^4G_1 = \varphi^2(G_1)$, and therefore $rG_1 = (|u|^4 - |u|^2 + 1)G_1 = \varphi^2(G_1) + \varphi(G_1) + G_1 = 0$.

  \emph{$p$ is prime.} This is the elliptic-curve primality argument with complex multiplication \cite{AtkinMorain93}, except that a trivial bound replaces Hasse's theorem. Suppose $p$ is composite and let $q$ be its smallest prime factor, so $q^2 \le p$. Reduce modulo $q$. The point $G_1$ is affine, hence nonzero, and $rG_1 = 0$ with $r$ prime, so $r$ divides $|E(\F_q)|$. Each $x \in \F_q$ is the first coordinate of at most two points, so $|E(\F_q)| \le 2q + 1$. Hence $(r-1)^2 \le 4q^2 \le 4p$, but $(r-1)^2 > 2^{508}$ and $4p < 2^{383}$. (The argument uses that $E(\F_q)$ is a group. The discriminant of $E$ is $-2^8\cdot 3^3$, and $p \equiv 1 \pmod 6$ excludes $q \in \{2,3\}$, so the reduced curve is smooth. Lean does not need this remark, since Mathlib's points are nonsingular points, which form a group in any case.)

  That $r$ divides $p^{12} - 1$ is a division of integers.
\end{proof}

\subsection{The tower}

\begin{lemma}[The field $\F_{p^{12}}$]
  \label{lem:bls-tower}
  Let $\F_{p^2} := \F_p[\alpha]/(\alpha^2+1)$, $\xi := 1 + \alpha$, $\F_{p^6} := \F_{p^2}[v]/(v^3-\xi)$ and $\F_{p^{12}} := \F_{p^6}[w]/(w^2-v)$.
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=1pt]
    \item The three polynomials are irreducible, so $\F_{p^{12}}$ is a field with $p^{12}$ elements. Moreover $\alpha^{p^6} = \alpha$, $v^{p^6} = v$ and $w^{p^6} = -w$.
    \item If $K$ is an extension field of $\F_p$ with elements satisfying \eqref{eq:tower}, there is a unique $\F_p$-homomorphism $\F_{p^{12}} \to K$ mapping $\alpha$, $v$, $w$ to them, and it is injective.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (1) The polynomials have degree $2$ or $3$, so it suffices that they have no roots.

  Since $p \equiv 3 \pmod 4$, $-1$ is not a square in $\F_p$. Let $\zeta_6 := 2^{(p-1)/6} \bmod p$; its value, computed by a certificate, is in \Cref{tab:bls-params}. It satisfies $\zeta_6 = \beta + 1$, $\zeta_6^3 = -1$ and $\zeta_6^2 \neq 1$. So $2$ is neither a square nor a cube in $\F_p$. The norm $\F_{p^2} \to \F_p$ maps $\xi$ to $2$, so $\xi$ is neither a square nor a cube in $\F_{p^2}$, and $X^3 - \xi$ is irreducible. The norm $\F_{p^6} \to \F_{p^2}$ maps $v$ to $\xi$, so $v$ is not a square in $\F_{p^6}$, and $X^2 - v$ is irreducible.

  We have $\alpha^p = -\alpha$ and $\xi^{p+1} = (1-\alpha)(1+\alpha) = 2$. As $w^6 = \xi$,
  \[
    w^{p^2-1} = \xi^{(p+1)(p-1)/6} = 2^{(p-1)/6} = \zeta_6 .
  \]
  So $w^{p^6} = \zeta_6^3w = -w$ and $v^{p^6} = (w^{p^6})^2 = v$.

  (2) This is the universal property of the quotient rings, applied three times. A homomorphism from a field is injective.
\end{proof}

(For the last irreducibility the Lean proof compares coefficients instead of using the norm.)

\subsection{The pairing value}

\begin{theorem}[BLS12-381]
  \label{thm:bls12381}
  Let $\mathbf{m}, \mathbf{c} \in \N^{12}$ be the vectors defined in \code{Challenge.lean} for the Miller loop and for the pairing; $\mathbf{c}$ is printed in \Cref{tab:bls-pairing}.
  \begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
    \item $p$ and $r$ are prime and $r \mid p^{12} - 1$.
    \item There is an extension field of $\F_p$ with elements satisfying \eqref{eq:tower}.
    \item Let $K$ be any extension field of $\F_p$ with elements $\alpha, v, w$ satisfying \eqref{eq:tower}. Then $G_1$ and $G_2$ are nonsingular points of $E(K)$ with $rG_1 = rG_2 = 0$. Put $f := \mloop_{|u|}(G_2,G_1)$ and $e := f^{(p^{12}-1)/r}$.
      \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
        \item \Cref{alg:miller} ends with the point $|u|G_2$, and $f = \towerEval(\alpha,v,w;\mathbf{m})$.
        \item $e = \towerEval(\alpha,v,w;\mathbf{c})$.
        \item $e^{-1} = \towerEval(\alpha,v,-w;\mathbf{c}) = \ate_u(G_2,G_1)$. (If $K$ is larger than $\F_{p^{12}}$, the exponent in $\ate_u$ is still $(p^{12}-1)/r$.)
        \item $e \neq 1$, $e^r = 1$, and
          \[
            \mloop_{|u|}(G_2,2G_1)^{(p^{12}-1)/r} = e^2 = \mloop_{|u|}(2G_2,G_1)^{(p^{12}-1)/r} .
          \]
      \end{itemize}
  \end{enumerate}
\end{theorem}

The value $e$ is what \code{py\_ecc} returns (we compared with version 8.0.0), and $e^{-1}$ is the test vector of the CFRG draft \cite[App.~C]{IETFPairingFriendlyCurves}. Version~11 of the draft, which the Lean files cite, has the same vector in its Appendix~B. These two comparisons were made outside Lean.

\begin{proof}
  (1) and (2) are \Cref{lem:bls-prime,lem:bls-tower}. We prove (3) for $K = \F_{p^{12}}$; the general case follows by applying the embedding of \Cref{lem:bls-tower}(2), which respects the group law, the loop, $\towerEval$ and, by \Cref{lem:field-map}, the ate pairing.

  \emph{The loop.} The points $kG_2$ have the form $(x_1/w^2, y_1/w^3)$ with $(x_1,y_1) \in E'(\F_{p^2})$, so the additions take place in $\F_{p^2}$. For a step at $(x_1,y_1)$ with slope $\lambda$ on $E'$ and result $(x_3,y_3)$ we clear denominators:
  \[
    w^3\,\ell^{\mathrm{ex}}(G_1) = (\lambda x_1 - y_1) - \lambda x(G_1)\,v + y(G_1)\,vw, \qquad
    w^3\,\vertf^{\mathrm{ex}}(G_1) = -x_3w + x(G_1)\,vw .
  \]
  The second is nonzero because $x(G_1) \neq 0$ in $\F_p$. The certificate keeps $f$ as a fraction of two elements of $\F_{p^{12}}$, multiplied by Karatsuba's method, so no inversion in $\F_{p^{12}}$ occurs. It stores the inverses in $\F_{p^2}$ needed for the slopes. Its $63$ steps, five of which include an addition, are divided into four chains. The last check is that the denominator times $\towerEval(\alpha,v,w;\mathbf{m})$ equals the numerator.

  \emph{The order of $G_2$.} The loop has produced $|u|G_2$. A certificate computes $\gamma := \xi^{(p-1)/6} \in \F_{p^2}$, so $w^p = \gamma w$, and comparing coordinates shows $\pi(G_2) = -|u|G_2$. On the other hand, $w^{p^2} = \zeta_6w$ gives
  \[
    |u|^2G_2 = \pi^2(G_2) = \bigl(\zeta_6^{-2}x(G_2),\, \zeta_6^{-3}y(G_2)\bigr) = \bigl(\beta'x(G_2),\, -y(G_2)\bigr), \qquad \beta' := -\zeta_6 = \beta^2 .
  \]
  This is the relation of \Cref{lem:bls-prime} with the other cube root of unity, $\beta'$ in place of $\beta$, and $rG_2 = 0$ follows as before.

  \emph{The final exponentiation.} Let $M := (p^{12}-1)/r$ and $k_3 := (|u|+1)/3$. Then $p + |u| = k_3(|u|+1)r$, and
  \[
    M = (p^6-1)(p^2+1)\Bigl(k_3(|u|+1)(p-|u|)(p^2+|u|^2-1) + 1\Bigr)
  \]
  by \cite{HayashidaHayasakaTeruya2020}. Powers of $p$ are computed with Frobenius, and divisions are replaced by checked products. We compute in turn
  \begin{align*}
    f_0 &= f^{p^6-1} & &\text{from } f_0f = f^{p^6}, &
    f_1 &= f_0^{p^2}f_0, \\
    g_1 &= f_1^{k_3}, & & &
    g_2 &= g_1^{|u|}g_1, \\
    g_3 &= g_2^{p-|u|} & &\text{from } g_3\,g_2^{|u|} = g_2^p, &
    g_4 &= g_3^{p^2+|u|^2-1} \quad\text{from } g_4g_3 = (g_3^{|u|})^{|u|}g_3^{p^2},
  \end{align*}
  and $f^M = g_4f_1$. Five certificates cover the exponentiations by $k_3$ and $|u|$. The constant coordinate of $f$, and that of $e - 1$, are invertible modulo $p$, so $f \neq 0$ and $e \neq 1$. Then $e^r = f^{p^{12}-1} = 1$. Since $p^6 - 1$ divides $M$, $p^{12} - 1$ divides $M(p^6+1)$, so $e^{p^6+1} = 1$ and $e^{-1} = e^{p^6} = \towerEval(\alpha,v,-w;\mathbf{c})$ by \Cref{lem:bls-tower}(1).

  \emph{The two conventions.} Let $Q \in E[r]$ and $P \in E(\F_p)$ be nonzero with $\pi Q = uQ$. From $r - (u-1)(u^3+u^2) = 1$ we get $\gcd(u-1,r) = 1$, so $P$ is not a multiple of $Q$, as in the proof of \Cref{thm:optimal-ate}, and $\evalAt_P(f_{|u|,Q}) = \mloop_{|u|}(Q,P)$ by \Cref{thm:miller-exec}. By definition $f_{u,Q} = (f_{|u|,Q}\vertf_{|u|Q})^{-1}$. The factor $\varepsilon := \evalAt_P(\vertf_{|u|Q}) = x(P) - x(|u|Q)$ is nonzero. It lies in $\F_{p^6}$: since $r(|u|^2+1) = |u|^6 + 1$, we have $\pi^6(|u|Q) = u^6|u|Q = -|u|Q$, so $\pi^6$ fixes $x(|u|Q)$. As $p^6 - 1$ divides $M$, $\varepsilon^M = 1$, and
  \begin{equation}
    \label{eq:conv-reconcile}
    \ate_u(Q,P) = \bigl(\mloop_{|u|}(Q,P)^M\bigr)^{-1} .
  \end{equation}
  For $Q = G_2$ and $P = G_1$ this is $e^{-1}$.

  \emph{Bilinearity.} We check the hypotheses of \Cref{thm:optimal-ate}(2). $E$ is smooth over $\F_p$ and $|E(\F_{p^{12}})| \ge r > 8$. Since $p \equiv u \pmod r$, we have $r \mid u^{12} - 1$ and $c \equiv 12u^{11} \not\equiv 0 \pmod r$. So $\ate_u$ is bilinear on $\G_2 \times \G_1$, and \eqref{eq:conv-reconcile} translates $\ate_u(G_2,2G_1) = \ate_u(G_2,G_1)^2 = \ate_u(2G_2,G_1)$ into the last claim.
\end{proof}

The proof shows more than \Cref{thm:bls12381} states. We record the general form, which the Lean files do not contain as a theorem.

\begin{corollary}[Bilinearity for BLS12-381]
  \label{cor:bls-bilinear}
  Let $K = \F_{p^{12}}$, $\G_2 = \{Q \in E[r] : \pi Q = uQ\}$ and $\G_1 = \{P \in E(K) : \pi P = P\} = E(\F_p)$. Then $\ate_u$ is bilinear on $\G_2 \times \G_1$. For all $a, b \in \Z$,
  \[
    \ate_u(aG_2,bG_1) = \ate_u(G_2,G_1)^{ab} = e^{-ab} ,
  \]
  and this is $1$ if and only if $r \mid ab$. If $aG_2 \neq 0$ and $bG_1 \neq 0$, then also $\mloop_{|u|}(aG_2,bG_1)^{(p^{12}-1)/r} = e^{ab}$.
\end{corollary}

\begin{proof}
  The proof of \Cref{thm:bls12381} verifies the hypotheses of \Cref{thm:optimal-ate}(2) for $E$, $u$ and $r$, shows $G_2 \in \G_2$, and clearly $G_1 \in \G_1$. This gives bilinearity and the formula for $\ate_u(aG_2,bG_1)$. The element $e$ has order $r$, because $r$ is prime, $e^r = 1$ and $e \neq 1$. The last claim is \eqref{eq:conv-reconcile}.
\end{proof}

\subsection{Running the loop}
\label{sec:exec}

The field $\F_{p^{12}}$ above is a quotient of polynomial rings, on which Lean cannot compute. The module \code{ExecutableBLS12381} defines a type \code{Fp12Exec} with the same tower structure and computable operations, inverts elements by norms down the tower, and embeds the type into $\F_{p^{12}}$. The field axioms are pulled back along the embedding, and \Cref{thm:bls12381}(3) applies to \code{Fp12Exec}. So the function \code{millerLoopExec} of the formal statements can be run with \code{\#eval}. The file \code{README.md} in the repository contains the commands. They return the vectors $\mathbf{m}$ and $\mathbf{c}$. On an Intel Xeon W-2135 the command for one pairing takes $5.7$\,s and the one for all three pairings of \Cref{thm:bls12381} takes $10.7$\,s, of which $3.2$\,s are spent loading the library (medians of three runs). An \code{\#eval} runs compiled or interpreted code outside the kernel and proves nothing; no theorem here depends on it.

\section{The formal development}
\label{sec:verification}

The development uses Lean \code{v4.35.0} and the matching version of Mathlib (commit \code{56a0058}). It has two parts. The file \code{Challenge.lean}, $281$ lines long, imports only Mathlib. It contains the definitions of \Cref{sec:prelim} and the ten theorem statements, each with \code{sorry} in place of a proof. It is meant to be read: someone who wants to know what is claimed need not look further. The proofs are in $33$ modules with $17{,}989$ lines, which contain no \code{sorry}, \code{admit} or \code{native\_decide}. The module \code{Solution.lean} exports the ten theorems under the names used in \code{Challenge.lean}. (In the build configuration the warning about \code{sorry} is switched off for \code{Challenge.lean} and for no other module.) \Cref{tab:lean-map} lists the declarations. The directories \code{M1} to \code{M5} correspond to \Cref{sec:m1,sec:m2,sec:m3,sec:m4,sec:m5}.
\ifanonymous
  A link to the repository will be added after review.
\else
  The repository is \url{https://github.com/sorukumar/ec-pairings-miller-lean}.
\fi

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{5pt}
  \renewcommand{\arraystretch}{1.08}
  \begin{tabular}{@{}lL{6.9cm}L{7.6cm}@{}}
    \toprule
    Theorem & Lean declaration (namespace \leanref{EcPairingsMiller}) & Modules \\
    \midrule
    \ref{thm:dedekind} & \leanref{coordinateRing\_isDedekindDomain\_and\_} \leanref{principal\_deg\_zero} & \leanref{M1/Dedekind}, \leanref{Valuations}, \leanref{PrincipalDivisors} \\
    \ref{thm:line-divisors} & \leanref{line\_and\_vertical\_divisor\_group\_law} & \leanref{M1/LineDivisors} \\
    \ref{thm:weil-reciprocity} & \leanref{weil\_reciprocity} & \leanref{M2/EvalAt}, \leanref{TameSymbol}, \leanref{NormReciprocity} \\
    \ref{thm:miller-fun} & \leanref{miller\_function\_divisor\_existence} & \leanref{M3/MillerDivisors} \\
    \ref{thm:weil-basic} & \leanref{weil\_pairing\_well\_defined\_bilinear\_} \leanref{alternating} & \leanref{M3/WeilBasic} \\
    \ref{thm:weil-nondeg} & \leanref{weil\_pairing\_nondegenerate} & \leanref{M3/Translation}, \leanref{Endomorphisms}, \leanref{Parallelogram}, \leanref{GaloisDescent}, \leanref{NonDegeneracy} \\
    \ref{thm:miller-exec} & \leanref{executable\_miller\_loop\_eq\_divisor\_function} & \leanref{M4/MillerExec} \\
    \ref{thm:tate} & \leanref{tate\_pairing\_well\_defined\_and\_bilinear} & \leanref{M4/FieldMapEval}, \leanref{TatePairing} \\
    \ref{thm:optimal-ate} & \leanref{optimal\_ate\_pairing\_bilinear\_and\_} \leanref{tate\_relation} & \leanref{M4/OptimalAte} \\
    \ref{thm:bls12381} & \leanref{bls12381\_concrete\_optimal\_ate\_evaluation} & \leanref{M5/Chain}, \leanref{PrimeCert}, \leanref{TowerField}, \leanref{Fp12Arith}, \leanref{MillerCert}, \leanref{FinalExpCert}, \leanref{TransportAndAte} \\
    \addlinespace
    --- & \leanref{Fp12Exec} (\Cref{sec:exec}) & \leanref{ExecutableBLS12381} \\
    \bottomrule
  \end{tabular}
  \caption{Theorems and Lean declarations.}
  \label{tab:lean-map}
\end{table}

\paragraph{What has to be trusted.}
The ten theorems depend on the axioms \code{propext}, \code{Classical.choice} and \code{Quot.sound}, the usual ones in Mathlib. One also has to trust a kernel. The kernel computes with natural numbers through the GMP library, and the computations behind \Cref{thm:bls12381} rely on it. Beyond Lean's own kernel, we had the proofs checked by \code{leanchecker -{}-paranoid}, \code{lean4lean} \cite{Lean4Lean}, \code{nanoda}, \code{con-leche} and \code{con-ron}, through a comparator program that also confirms that the statements proved are those of \code{Challenge.lean} and that no other axiom is used. All six accept. This covers the ten theorems and the roughly $32{,}400$ declarations they depend on, but not the module \code{ExecutableBLS12381}. The comparator was run with its sandbox switched off (\code{-{}-inadvisably-no-sandbox}). The sandbox protects against proof files written to interfere with the checking process, so a reader who does not trust our files should repeat the run with it.

\section{Proof engineering, measurements and lessons}
\label{sec:engineering}

This section reports what the development costs to check, tests the design of the certificates in \Cref{sec:chains}, and collects what we would tell someone starting a similar project. All times were measured on an Intel Xeon W-2135 (3.70\,GHz, six cores) with 128\,GB of memory, one Lean process at a time, with the imported files already compiled. \emph{Kernel time} is the entry ``type checking'' of \code{lean -{}-profile}. The raw numbers are in \code{paper/data/benchmarks.json}, and \code{paper/scripts/plot\_benchmarks.py} generates the tables and the figure from them.

\subsection{Cost of the development}
\label{sec:cost}

Each module of \code{EcPairingsMiller} was checked three times in succession under Ubuntu Linux~6.8, Lean \code{v4.35.0} and Mathlib commit \code{56a0058}, pinned to six hardware threads (\code{taskset -c 6-11}); each run includes roughly $1.4$\,s of import overhead. \Cref{tab:cost} summarizes the medians and ranges.

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
 & & \multicolumn{2}{c}{Source, KB} & & & & \\
\cmidrule(lr){3-4}
Part & Lines & Written & Generated & Wall, s & CPU, s & Kernel, s & Peak, GB \\
\midrule
Definitions & 164 & 12 & --- & 3 {\scriptsize (3--3)} & 4 {\scriptsize (4--4)} & 0.2 {\scriptsize (0.2--0.2)} & 1.4 \\
Divisors (\S\ref{sec:m1}) & 1,868 & 98 & --- & 23 {\scriptsize (23--23)} & 40 {\scriptsize (40--40)} & 1.8 {\scriptsize (1.7--1.9)} & 1.9 \\
Reciprocity (\S\ref{sec:m2}) & 3,154 & 165 & --- & 26 {\scriptsize (26--26)} & 56 {\scriptsize (55--56)} & 4.6 {\scriptsize (4.6--4.6)} & 2.0 \\
Weil pairing (\S\ref{sec:m3}) & 6,240 & 341 & --- & 117 {\scriptsize (117--118)} & 210 {\scriptsize (209--211)} & 15.7 {\scriptsize (15.6--15.8)} & 2.5 \\
Loop, Tate, ate (\S\ref{sec:m4}) & 2,123 & 112 & --- & 27 {\scriptsize (27--27)} & 46 {\scriptsize (45--46)} & 1.8 {\scriptsize (1.8--1.8)} & 2.0 \\
BLS12-381 (\S\ref{sec:m5}) & 3,881 & 203 & 948 & 44 {\scriptsize (44--44)} & 84 {\scriptsize (83--84)} & 6.8 {\scriptsize (6.7--7.0)} & 2.1 \\
Executable tower (\S\ref{sec:exec}) & 523 & 27 & --- & 6 {\scriptsize (6--6)} & 12 {\scriptsize (12--12)} & 0.8 {\scriptsize (0.8--0.8)} & 2.0 \\
\midrule
Total & 17,953 & 957 & 948 & 246 {\scriptsize (246--248)} & 449 {\scriptsize (448--451)} & 31.7 {\scriptsize (31.6--32.0)} & 2.5 \\
\bottomrule
\end{tabular}

  \caption{Size and checking cost by part across the $32$ modules of \code{EcPairingsMiller} (excluding the $36$-line export file \code{Solution.lean}). Generated bytes count the $33$ certificate lines longer than $1{,}000$ bytes; times are medians (ranges) over three runs with prebuilt dependencies.}
  \label{tab:cost}
\end{table}

Two facts stand out. First, the algebraic geometry costs the kernel more than the concrete cryptography: \Cref{sec:m3} (Weil pairing and non-degeneracy) takes $15.7$\,s of kernel time---half the $31.7$\,s total---and $117$\,s of wall time, whereas all of \Cref{sec:m5} (BLS12-381 primality, tower, Miller loop and final exponentiation) takes $6.8$\,s of kernel time (\code{M5/MillerCert}: $1.97$\,s; \code{M5/FinalExpCert}: $1.73$\,s; \code{M5/PrimeCert}: $0.68$\,s). Second, line counts mislead on source size: $33$ generated certificate lines hold $948$\,KB, nearly half of the $1{,}905$\,KB across \code{EcPairingsMiller}.

\subsection{Are the balanced trees worth it?}
\label{sec:ablation}

We wrote the certificates as balanced trees because we expected that the kernel would not get through a long sequential computation: we feared that unevaluated terms would pile up. We had not tested this. To test it, we generated files that check the same result in different ways and timed each of them five times. The \emph{right-linear} and \emph{left-linear} trees store the same intermediate states as the balanced one and use the same checker. In the variant \emph{nothing stored}, a recursive function computes the result from the input and the kernel compares it with the expected value. On $E(\F_p)$ and in the Miller loop this includes computing the inverses, by Euclid's algorithm. (Fermat's little theorem, with $381$ squarings per inverse, is slower still: $1.4$\,s and $2.6$\,s.) For the Miller loop there is also a variant \emph{inverses only}, which stores the inverses in $\F_{p^2}$ but no slopes, points or accumulators. \Cref{fig:ablation,tab:ablation} show the result.

\begin{figure}[t]
  \centering
  \includegraphics{figures/kernel_ablation.pdf}
  \caption{Kernel time for checking the same results with and without stored intermediate values. Medians of five runs; vertical bars in (a) and thick lines in (b) show the range. In (a) the three trees nearly coincide. The numbers are in \Cref{tab:ablation}.}
  \label{fig:ablation}
\end{figure}

\begin{table}[t]
  \centering
  \footnotesize
  \setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
 & \multicolumn{4}{c}{Kernel time in ms: median (range)} & \multicolumn{2}{c@{}}{Source, KB} \\
\cmidrule(lr){2-5}\cmidrule(l){6-7}
Computation, steps & Balanced & Right-linear & Left-linear & Nothing stored & Tree & None \\
\midrule
$\F_p$, 64 & 21.9 {\scriptsize (20.8--22.6)} & 21.0 {\scriptsize (12.7--22.9)} & 21.7 {\scriptsize (21.1--22.1)} & 11.6 {\scriptsize (10.2--17.5)} & 9 & 0.6 \\
$\F_p$, 256 & 51 {\scriptsize (50--53)} & 52 {\scriptsize (51--53)} & 50 {\scriptsize (48--52)} & 31 {\scriptsize (26--40)} & 36 & 0.6 \\
$\F_p$, 378 & 66 {\scriptsize (65--67)} & 66 {\scriptsize (66--68)} & 64 {\scriptsize (63--65)} & 43 {\scriptsize (40--49)} & 53 & 0.7 \\
$\F_p$, 756 & 112 {\scriptsize (112--115)} & 115 {\scriptsize (113--136)} & 114 {\scriptsize (108--122)} & 73 {\scriptsize (60--75)} & 106 & 0.8 \\
$\F_p$, 2,000 & 281 {\scriptsize (280--285)} & 276 {\scriptsize (273--283)} & 289 {\scriptsize (281--290)} & 178 {\scriptsize (177--185)} & 280 & 1.2 \\
$\F_p$, 5,000 & 724 {\scriptsize (717--763)} & 688 {\scriptsize (684--699)} & 716 {\scriptsize (702--728)} & 460 {\scriptsize (440--496)} & 701 & 2.1 \\
\addlinespace
$\F_{p^{12}}$, 63 & 354 {\scriptsize (350--368)} & 358 {\scriptsize (352--392)} & 358 {\scriptsize (355--362)} & 329 {\scriptsize (314--356)} & 95 & 3.4 \\
$\F_{p^{12}}$, 252 & 1,660 {\scriptsize (1,650--1,720)} & 1,670 {\scriptsize (1,650--1,690)} & 1,670 {\scriptsize (1,640--1,690)} & 1,550 {\scriptsize (1,520--1,570)} & 374 & 3.5 \\
\addlinespace
$E(\F_p)$, 68 & 41 {\scriptsize (29--43)} & 42 {\scriptsize (42--62)} & 41 {\scriptsize (40--42)} & 968 {\scriptsize (955--1,020)} & 34 & 2.1 \\
Miller loop, 63 & 1,270 {\scriptsize (1,260--1,300)} & 1,270 {\scriptsize (1,260--1,280)} & 1,270 {\scriptsize (1,260--1,910)} & 2,120 {\scriptsize (2,100--2,150)} & 237 & 5.2 \\
\quad inverses only & & & & 1,140 {\scriptsize (1,120--1,180)} & & 22 \\
\bottomrule
\end{tabular}

  \caption{Kernel time and size of the generated source file, for the balanced tree and for the variant that stores nothing. The last row is the variant \emph{inverses only}. The base-field rows raise $5$ to an exponent with the given number of bits.}
  \label{tab:ablation}
\end{table}

The shape of the tree makes no difference that we can measure at the sizes that occur for BLS12-381, which are at most $379$ steps in $\F_p$ and $63$ steps in $\F_{p^{12}}$. At $5{,}000$ steps the balanced tree is, if anything, the slowest of the three. More to the point, the exponentiations need no certificate. Direct evaluation is faster at every size, by a third or more in $\F_p$ and by $7\%$ in $\F_{p^{12}}$, and its source file does not grow with the computation. The sequential evaluation we were afraid of works, at least when the accumulator consists of numerals that the kernel reduces with GMP at each step.

To check whether this depends on \code{decide +kernel}, we repeated the tree benchmarks for $\F_p$ ($378$, $2{,}000$ and $5{,}000$ steps), $\F_{p^{12}}$ ($63$ steps) and the Miller loop ($63$ steps) using \code{rfl} instead (three runs each). The picture is unchanged: at $63$ steps in $\F_{p^{12}}$, balanced, left-linear and right-linear trees take $344$, $343$ and $354$\,ms; for the Miller loop they take $1{,}280$, $1{,}260$ and $1{,}260$\,ms; and at $5{,}000$ steps in $\F_p$ they take $706$, $709$ and $746$\,ms (within $6\%$ of one another and of \code{decide +kernel}).

Inverses are different. A stored inverse is checked by one multiplication, and computing it takes hundreds of steps. Storing the inverses speeds up the scalar multiplication on $E(\F_p)$ by a factor of $23$ and the Miller loop, in its best variant, by a factor of $1.9$. But the inverses are all that is worth storing. The variant with inverses only is the fastest for the Miller loop, and its file has $22$\,KB where the balanced tree needs $237$\,KB.

If we wrote the certificates again, we would store inverses and nothing else. The five exponentiation certificates of \Cref{thm:bls12381}, about $90$\,KB each, would then shrink to a few lines. We have left them as they are, since they are correct and the gain in time is small. EthLib went through the same change: an earlier version stored $4{,}313$ intermediate powers in about $13$\,MB of source, and the present one evaluates the pairing directly \cite[pull requests 100 and 505, issue 125]{EthLib}.

\subsection{Design choices}
\label{sec:lessons}

\paragraph{Infinity without a projective model.}
The order at $0$ is minus the degree of the norm to $K[X]$, and $\lcInf$ takes the place of a local parameter there. So we never glue charts, and most statements about $0$ become statements about degrees of polynomials. The price is that $0$ is treated separately from the affine points: \Cref{lem:eval-ring,lem:tame-alg} have their own cases for it, and \Cref{lem:trans-formal}(2) computes in the coordinates $t = -x/y$ and $s = -1/y$ by hand.

\paragraph{Normalized functions.}
A Miller function is usually defined up to a constant, or by a choice of uniformizer. All our functions have $\lcInf = 1$. Equality of divisors therefore gives equality of functions, and the identity $f_{a+b,P} = f_{a,P}\,f_{b,P}\,g_{aP,bP}$ holds as stated, over any field. No later proof has to keep track of constants, and \Cref{thm:miller-exec} can assert that the loop returns the value of the function rather than a multiple of it.

\paragraph{Pole degrees instead of division polynomials.}
The usual computation of $|E[n]|$ needs the degrees and the coprimality of the division polynomials, or the theory of isogenies. The parallelogram law of \Cref{lem:parallelogram} needs one polynomial identity, which \code{ring} proves, and the fact that principal divisors have degree $0$, which we had anyway.

\paragraph{Points over the function field.}
Translations and multiplication by $n$ are obtained by calculating with the generic point in $W(K(W))$, so that Mathlib's group law gives every identity between them. The mathematics becomes short, but elaboration becomes slow. \code{M3/Endomorphisms.lean} is the slowest file in the repository at $37.2$\,s wall time and $5.40$\,s kernel time, with $25.4$\,s spent in type-class inference and $34.5$\,s in tactics (summed across worker threads); \code{M3/Translation.lean} takes $23.7$\,s wall time ($18.3$\,s in type-class inference). Repeatedly querying field and algebra instances on the base-changed curve $W_{K(W)}$ dominates elaboration.

\paragraph{A case that the written proof missed.}
Our written proof of \Cref{lem:norm-reciprocity} computed the order of $s = h + \sigma(h)$ at a point with $P_0 = -P_0$ and overlooked that $s$ can be zero. The Lean proof has the case, because the order of $s$ can only be used after showing $s \neq 0$. The gap came to light when the manuscript was reviewed against the Lean code. A formal proof does not correct the paper that accompanies it, and the comparison has to be made separately.

\paragraph{Tables generated from the source.}
The same applies to constants. In a draft of this paper, two of the numbers in \Cref{app:bls-vectors} were wrong, although the Lean files had the right ones. The tables are now produced from the Lean files by a script, which reads them back and compares.

\subsection{Total functions and unused hypotheses}
\label{sec:totalized}

The defaults described in \Cref{sec:prelim} (order $0$ for the zero function, value $0$ at a pole, representatives chosen by \code{Classical.choose}) keep the statements short, since no function needs a proof as an argument. They also mean that a statement can be true for an uninteresting reason, and a reader has to look for this. For instance, the ate pairing is defined for every $u$ and every pair of points, but only the hypotheses of \Cref{thm:optimal-ate} make it a pairing.

Some hypotheses in the formal statements are not needed. \Cref{thm:weil-basic} assumes $n \neq 0$ in $K$ and \Cref{thm:optimal-ate} assumes $k \ge 1$ and $u \neq 0$, and the proofs use none of them. We wrote the statements before the proofs and did not change them afterwards. The theorems are a little weaker than they could be, but not wrong. In \Cref{thm:weil-nondeg} the hypothesis $n \neq 0$ in $K$ is necessary.

\subsection{What could go into Mathlib}
\label{sec:upstream}

Five parts do not depend on pairings and would be useful in Mathlib: the instance \code{IsDedekindDomain} for the coordinate ring of a smooth curve; the divisors of lines and verticals, which connect the existing map from points to the class group with divisors; the tame symbol and its product formula; the automorphisms $\tau_Q^*$ of the function field; and $|E[n]| = n^2$. The last would follow Stoll's \code{addSubMap} closely and could use his identities instead of ours. The divisors and the tame symbol would first have to be restated in Mathlib's language of valuations and height-one primes. None of this has been submitted yet.

\section{Limitations}
\label{sec:scope}

\begin{itemize}[leftmargin=*,itemsep=2pt]
  \item Over a field that is not algebraically closed, divisors see only rational points. The degree formula, reciprocity and the results on the Weil pairing are therefore stated over algebraically closed fields, and \Cref{thm:tate,thm:optimal-ate} pass to $\Kbar$ and back.
  \item We do not prove that the reduced Tate pairing is non-degenerate. \Cref{thm:optimal-ate}(3) says when the ate and Tate pairings are trivial on the same arguments, and \Cref{thm:bls12381} shows that the BLS12-381 pairing is not trivial.
  \item The hypothesis $|W(K)| > 8$ in \Cref{thm:tate,thm:optimal-ate} provides the shifts. We have not tried to remove it for small curves.
  \item \Cref{thm:optimal-ate} covers one Miller function, not the products used for optimal pairings on other families.
  \item For BLS12-381 we prove $rG_1 = 0$ and $rG_2 = 0$, but not the orders of $E(\F_p)$ and $E'(\F_{p^2})$.
  \item The theorems concern mathematical functions. They say nothing about projective formulas, constant-time execution or memory safety of a production implementation. Bridging \Cref{thm:bls12381} to verified code such as that of \cite{ErbsenPGSC19,HvassAranhaSpitters23,AUCOBRAAUCurves}, which could then discharge its hypotheses on the pairing, would be a natural next step.
\end{itemize}

\section*{Use of AI tools}

The author formulated the problem, set the architecture, reviewed the formal statements, and takes responsibility for the content of the paper. AI agents (Gemini and Claude) played a substantial role. Working from the author's plan, they drafted the file of formal statements and most of the Lean~4 proofs, generated the arithmetic certificates, ran the benchmarks, and helped to write and revise the manuscript. Every formal theorem has been checked by Lean's kernel, which does not depend on how a proof was found.

\appendix
\section{BLS12-381 constants}
\label{app:bls-vectors}

The numbers in \Cref{tab:bls-params,tab:bls-pairing} are hexadecimal, with leading zeros. They were not typed: the script \code{paper/scripts/extract\_bls\_tables.py} reads them from the Lean sources, checks the relations in the captions with its own integer arithmetic, and writes the tables. The vector $\mathbf{m}$ of the Miller loop is not printed; it is \code{bls12381\_miller\_vec} in \code{Challenge.lean}, and the script typesets it as well (\code{paper/tables/bls\_miller.tex}). The CFRG test vector $e^{-1}$ is obtained from \Cref{tab:bls-pairing} by replacing $c_6, \dots, c_{11}$ by $p - c_6, \dots, p - c_{11}$.

\begin{table}[htbp]
  \centering
  \footnotesize
  \renewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}l>{\ttfamily}l@{}}
\toprule
$p$ & 1a0111ea\,397fe69a\,4b1ba7b6\,434bacd7\,64774b84\,f38512bf \\
 & 6730d2a0\,f6b0f624\,1eabfffe\,b153ffff\,b9feffff\,ffffaaab \\
\addlinespace[2pt]
$r$ & 73eda753\,299d7d48\,3339d808\,09a1d805\,53bda402\,fffe5bfe \\
 & ffffffff\,00000001 \\
\addlinespace[2pt]
$|u|$ & d2010000\,00010000 \\
\addlinespace[2pt]
$\beta$ & 00000000\,00000000\,5f19672f\,df76ce51\,ba69c607\,6a0f77ea \\
 & ddb3a93b\,e6f89688\,de17d813\,620a0002\,2e01ffff\,fffefffe \\
\addlinespace[2pt]
$\zeta_6$ & 00000000\,00000000\,5f19672f\,df76ce51\,ba69c607\,6a0f77ea \\
 & ddb3a93b\,e6f89688\,de17d813\,620a0002\,2e01ffff\,fffeffff \\
\addlinespace[2pt]
$x(G_1)$ & 17f1d3a7\,3197d794\,2695638c\,4fa9ac0f\,c3688c4f\,9774b905 \\
 & a14e3a3f\,171bac58\,6c55e83f\,f97a1aef\,fb3af00a\,db22c6bb \\
\addlinespace[2pt]
$y(G_1)$ & 08b3f481\,e3aaa0f1\,a09e30ed\,741d8ae4\,fcf5e095\,d5d00af6 \\
 & 00db18cb\,2c04b3ed\,d03cc744\,a2888ae4\,0caa2329\,46c5e7e1 \\
\addlinespace[2pt]
$x(G_2')_0$ & 024aa2b2\,f08f0a91\,26080527\,2dc51051\,c6e47ad4\,fa403b02 \\
 & b4510b64\,7ae3d177\,0bac0326\,a805bbef\,d48056c8\,c121bdb8 \\
\addlinespace[2pt]
$x(G_2')_1$ & 13e02b60\,52719f60\,7dacd3a0\,88274f65\,596bd0d0\,9920b61a \\
 & b5da61bb\,dc7f5049\,334cf112\,13945d57\,e5ac7d05\,5d042b7e \\
\addlinespace[2pt]
$y(G_2')_0$ & 0ce5d527\,727d6e11\,8cc9cdc6\,da2e351a\,adfd9baa\,8cbdd3a7 \\
 & 6d429a69\,5160d12c\,923ac9cc\,3baca289\,e1935486\,08b82801 \\
\addlinespace[2pt]
$y(G_2')_1$ & 0606c4a0\,2ea734cc\,32acd2b0\,2bc28b99\,cb3e287e\,85a763af \\
 & 267492ab\,572e99ab\,3f370d27\,5cec1da1\,aaa9075f\,f05f79be \\
\bottomrule
\end{tabular}

  \caption{Parameters and generators. $\zeta_6 = 2^{(p-1)/6} \bmod p$, $\beta = \zeta_6 - 1$ is a primitive cube root of unity, $|u|^2G_1 = (\beta x(G_1), -y(G_1))$, and $x(G_2') = x(G_2')_0 + x(G_2')_1\alpha$, likewise for $y$.}
  \label{tab:bls-params}
\end{table}

\begin{table}[htbp]
  \centering
  \footnotesize
  \renewcommand{\arraystretch}{1.0}
\begin{tabular}{@{}l>{\ttfamily}l@{}}
\toprule
$c_{0}$ & 11619b45\,f61edfe3\,b47a15fa\,c1944252\,6ff489dc\,da25e591 \\
 & 21d99314\,38907dfd\,448299a8\,7dde3a64\,9bdba96e\,84d54558 \\
\addlinespace[2pt]
$c_{1}$ & 153ce14a\,76a53e20\,5ba8f275\,ef1137c5\,6a566f63\,8b52d34b \\
 & a3bf3bf2\,2f277d70\,f7631621\,8c0dfd58\,3a394b84\,48d2be7f \\
\addlinespace[2pt]
$c_{2}$ & 095668fb\,4a02fe93\,0ed44767\,834c915b\,283b1c6c\,a98c047b \\
 & d4c272e9\,ac3f3ba6\,ff0b05a9\,3e59c71f\,ba77bce9\,95f04692 \\
\addlinespace[2pt]
$c_{3}$ & 16deedaa\,683124fe\,72600851\,84d88f7d\,036b86f5\,3bb5b7f1 \\
 & fc5e2488\,14782065\,413e7d95\,8d179601\,09ea006b\,2afdeb5f \\
\addlinespace[2pt]
$c_{4}$ & 09c92cf0\,2f3cd3d2\,f9d34bc4\,4eee0dd5\,0314ed44\,ca5d30ce \\
 & 6a9ec053\,9be7a86b\,121edc61\,839ccc90\,8c4bdde2\,56cd6048 \\
\addlinespace[2pt]
$c_{5}$ & 111061f3\,98efc2a9\,7ff825b0\,4d21089e\,24fd8b93\,a47e41e6 \\
 & 0eae7e9b\,2a38d54f\,a4dedced\,0811c34c\,e528781a\,b9e929c7 \\
\addlinespace[2pt]
$c_{6}$ & 181414f7\,1cf9c11f\,9b1060ac\,800c903b\,1676d52b\,16251674 \\
 & f3df408a\,79cf5f1e\,91b0b36a\,8ef580e4\,4dd85264\,597046ef \\
\addlinespace[2pt]
$c_{7}$ & 11780ac3\,c545c705\,a3026d9f\,db4af55e\,ed32a2d7\,65557f59 \\
 & 8bba4c62\,6d657c12\,466c6f26\,3dfd8162\,55a2308d\,a4ccd83c \\
\addlinespace[2pt]
$c_{8}$ & 0b9f4a97\,f83340ba\,78c2be55\,d79fa3fc\,784d97a2\,2e14b058 \\
 & d1da3d51\,44892232\,f89d120c\,5d0d5f79\,097ab432\,bc9b3e9b \\
\addlinespace[2pt]
$c_{9}$ & 0a1ad2d1\,da290971\,360be31d\,875d054d\,fa8f6401\,ef4ef1e4 \\
 & 3339789b\,560e27c7\,da8014ff\,13b26a00\,a4e8b3ff\,5498eccd \\
\addlinespace[2pt]
$c_{10}$ & 09710eb1\,905115e5\,d0299652\,d3ceaeea\,f2fbcca0\,ba8423d5 \\
 & b134adb0\,f6a49daf\,4a2bec8b\,d60c7678\,50e2a995\,73b86133 \\
\addlinespace[2pt]
$c_{11}$ & 05ac909b\,08f9f5b3\,eaf9604f\,2787a41b\,96574464\,de4e9132 \\
 & d7131553\,d61b189d\,5cbf7476\,22fa9ee0\,595bfe50\,8888ec6e \\
\bottomrule
\end{tabular}

  \caption{The vector $\mathbf{c}$ with $e = \towerEval(\alpha,v,w;\mathbf{c}) = \mloop_{|u|}(G_2,G_1)^{(p^{12}-1)/r}$.}
  \label{tab:bls-pairing}
\end{table}

\begingroup
\small
\let\oldthebibliography\thebibliography
\renewcommand{\thebibliography}[1]{\oldthebibliography{#1}\setlength{\itemsep}{2pt plus 1pt minus 0.5pt}}
\bibliographystyle{alphadoi}
\bibliography{references}
\endgroup

\end{document}